\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=27mm,bottom=26mm,headheight=22pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage{microtype,titlesec,enumitem,fancyhdr,xcolor}
\definecolor{ink}{HTML}{141F2A}
\definecolor{navy}{HTML}{132F47}
\definecolor{sea}{HTML}{116660}
\definecolor{hint}{HTML}{455C6B}
\definecolor{thin}{HTML}{A3B9C2}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle=true,
 pdfauthor={Yiran Lv},
 pdftitle={An explicit finite reduction of the Borwein--Choi conjecture for cyclotomic Littlewood polynomials},
 pdfsubject={A bound on directed quotients and a reduction to finitely many lengths},
 pdfkeywords={cyclotomic Littlewood polynomials, Borwein--Choi conjecture, divisibility chains, mixed differences, finite reduction}]{hyperref}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt,parsep=1pt}
\titleformat{\section}{\bfseries\color{navy}\fontsize{14.2}{17}\selectfont\raggedright}{\thesection}{.68em}{}
\titleformat{\subsection}{\bfseries\color{sea}\fontsize{11.6}{14}\selectfont\raggedright}{\thesubsection}{.68em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{4pt}

\renewcommand{\headrule}{\hbox to\headwidth{\color{thin}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\color{navy}\small\thepage}\renewcommand{\headrule}{}}
\newtheoremstyle{statement}{7pt plus 2pt}{5pt plus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.47em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\itshape\color{sea}(#3)}}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newcommand{\step}[1]{\par\smallskip\noindent{\bfseries\color{navy}#1}\enspace\ignorespaces}
\newcommand{\prf}{\step{Proof.}}
\newcommand{\done}{\unskip\nobreak\hfill\penalty50\hskip.8em\hbox{\color{sea}\(\square\)}\par}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\lcm}{\operatorname{lcm}}
\DeclareMathOperator{\ord}{ord}
\author{Yiran Lv}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\thispagestyle{first}
\noindent{\color{sea}\sffamily\small Research manuscript\enspace\textperiodcentered\enspace Not peer reviewed\hfill 27 December 2026}\par
\vspace{1pt}
\noindent{\color{sea}\rule{\linewidth}{.8pt}}\par
\vspace{10pt}
{\centering\color{navy}\bfseries\fontsize{18.2}{22.5}\selectfont
An explicit finite reduction of the\\
Borwein--Choi conjecture for\\
cyclotomic Littlewood polynomials\par}
\vspace{5pt}
{\centering\color{ink}\large Yiran Lv\par}
\vspace{7pt}
\begin{list}{}{\leftmargin=1.4em\rightmargin=1.4em\topsep=0pt}
\item[]\small
{\bfseries\color{navy}Abstract.}\enspace
The Borwein--Choi conjecture asserts that every Littlewood polynomial whose roots lie on the unit circle admits a factorization into signed prime blocks. We show that the set of counterexample lengths is a finite union of sets of multiples and give an explicit bound for its minimal elements under divisibility. First we encode the coefficient sign changes by divisors of the length, called steps. An identity modulo \(8\) gives local equations in characteristic \(2\). We estimate both the sum of the indices in a vanishing relation and the sum of their complementary divisors. Two counting arguments and a local mean-square estimate then bound the numerator and denominator of the ratio of any two incomparable steps in lowest terms. Second, we use \(2\)-adic congruences and a trigonometric product with sparse frequencies to bound the degrees of ratios of polynomial sections. When two scales have the same finite record, we construct a counterexample whose length properly divides the original length. This yields a finite list of integer tests. We leave the full search open.

\smallskip
\noindent{\bfseries\color{navy}Keywords.}\enspace Cyclotomic Littlewood polynomials, divisibility chains, mixed differences, finite reduction.
\end{list}
\vspace{4pt}
\noindent{\color{thin}\rule{\linewidth}{.45pt}}\par

\section{The problem and the main results}\label{intro}
A \emph{Littlewood polynomial} of length \(N\) is a polynomial
\(P(x)=\sum_{j=0}^{N-1}a_jx^j\) with \(a_j\in\{-1,1\}\).
We call \(P\) \emph{cyclotomic} if all its complex roots lie on the unit circle.
We allow either sign for the leading coefficient. Write \(U_p(y)=1+y+\cdots+y^{p-1}\).

\step{Borwein--Choi conjecture \cite[Conjecture 4.1]{bc}.}
Every cyclotomic Littlewood polynomial has a \emph{standard representation}
\begin{equation*}
 P(x)=\sigma\prod_{i=1}^{k}U_{p_i}(\sigma_i x^{n_{i-1}}),
  \qquad n_0=1,\quad n_i=p_1\cdots p_i,\quad n_k=N ,
\end{equation*}
where the \(p_i\) are primes, with repetition allowed, and \(\sigma,\sigma_i\in\{1,-1\}\).

The converse follows from the uniqueness of mixed-radix expansions and the location of the roots of \(U_p\). For \(N=1\) we use the empty product. We call a polynomial \emph{standard} if it has such a representation.

For \(N>1\) we may arrange that \(a_0=a_1=1\) by changing the overall sign and replacing \(x\) by \(-x\) as needed. Both operations preserve the existence of a standard representation. Unless stated otherwise, we impose this normalization throughout. In Section~\ref{normal} we show that every normalized cyclotomic Littlewood polynomial determines a unique set of \emph{internal steps}
\(\mathcal D\subseteq\{q:q\mid N,\ 1<q<N\}\) such that
\begin{equation}\label{eq:1}
 a_j=(-1)^{\sum_{q\in\mathcal D}\lfloor j/q\rfloor}
          \qquad (0\le j<N).
\end{equation}
The polynomial is standard precisely when \(\mathcal D\) is a chain under divisibility.
If neither of two steps \(d,e\) divides the other, we call them \emph{incomparable}. The \emph{directed quotient} of the ordered pair \((d,e)\) is \(e/\gcd(d,e)\). Let \(R(P)\) be the largest directed quotient of an incomparable pair, with \(R(P)=1\) if there is no such pair.

\begin{theorem}[Absolute bound on quotients]\label{th:ratio}
Every cyclotomic Littlewood polynomial satisfies
\begin{equation}\label{eq:2}
 R(P)\le R_0,\qquad R_0=2^{\,2^{10^{12}}}.
\end{equation}
\end{theorem}

\begin{theorem}[Length reduction preserving the quotient bound]\label{th:length}
Let \(B\ge4\) be an integer. If there is a counterexample of length \(N_0\) with \(R(P)\le B\), then there is a counterexample of length \(N\mid N_0\) satisfying the same quotient bound and
\begin{equation*}
 N<\mathcal G(B),\qquad
        \mathcal G(B)=2^{\,2^{10^7 B^2\lceil\log_2 B\rceil^2}}.
\end{equation*}
\end{theorem}

\begin{corollary}[A finite set of minimal lengths]\label{cor:main}
There is a finite set \(\mathcal B\subset [2,\mathcal G(R_0))\cap\mathbb N\) such that a counterexample of length \(N_0\) exists if and only if \(b\mid N_0\) for some \(b\in\mathcal B\). One may take \(\mathcal B\) to consist of all counterexample lengths minimal under divisibility.
\end{corollary}

Theorem~\ref{th:ratio} places no prior restriction on the number or size of the prime factors of \(N\). The proof of Theorem~\ref{th:length} starts from a given quotient bound and is independent of Theorem~\ref{th:ratio}. Together the two theorems give one implication in Corollary~\ref{cor:main}. The reverse implication follows by repeating a block of coefficients. In particular, a single counterexample would give counterexamples of arbitrarily large length. Section~\ref{final} proves the corollary and gives a decision procedure using only integer arithmetic.

\subsection{Related work}
Borwein and Choi \cite{bc} used the Graeffe transform to study cyclotomic polynomials with odd coefficients. They proved the conjecture for odd lengths and treated lengths that are powers of \(2\). Using Ramanujan sums, Akhtari and Choi \cite{ac} established the conjecture for lengths \(2^\alpha p^\beta\), with \(p\) an odd prime, and for polynomials without repeated roots, among other cases. Hong and Cao \cite[Section 3]{hc} introduced \(E\)-transformations and used power sums of the roots to study the location of the first change in the coefficients and the resulting block structure.

The abstract of a working paper by Fathi \cite{kf} also describes a characterization of prime blocks by a divisibility chain of divisors encoding sign changes. To fix our conventions at the endpoints, we derive \eqref{eq:1} and the chain criterion directly from the cyclotomic factorization. Our main questions concern the size of the directed quotients when the steps fail to form a chain, and how a bound on these quotients yields a uniform bound on minimal lengths.

\subsection{Outline of the proof and notation}
Suppose the largest quotient \(R\) is very large. Local equations force two families of steps, each of size roughly \(\sqrt R\), such that every member of one family can be paired with every member of the other. Reversing the orientation of these pairs produces roughly \(R\) different large odd parts of directed quotients. We count again for each such odd part, choosing the orientation so that the resulting families of ordered pairs are disjoint. This gives roughly \(R^2\) ordered pairs. Both entries of every pair lie in the same initial interval, where a mean-square estimate allows only about \(R\) ordered pairs. Section~\ref{count} keeps track of the losses in these estimates.

For the length reduction we face a different difficulty. Even when all incomparable pairs have bounded quotients, the steps can grow along long divisibility chains. We group coefficients by residue modulo the least common multiple \(g\) of the small steps. In Section~\ref{scales} we show that at many scales the ratio of the generating polynomial of each class to that of the zero class has bounded degree. Section~\ref{splice} uses this bound to turn agreement of finite initial segments into an identity of rational functions. This identity lets us shorten a counterexample.

\begin{center}
  \includegraphics[width=.99\linewidth]{proof-map.pdf}\par
  \vspace{2pt}
  {\footnotesize\color{hint}\textbf{Figure 1.}\enspace Both arguments start from Lemma~\ref{lem:norm} and meet in Corollary~\ref{cor:main}.}
\end{center}

We write \((a,b)=\gcd(a,b)\), \([a,b]=\lcm(a,b)\), and use \([E]\) for the indicator of a statement \(E\). The symbol \([v]_m\) denotes the least nonnegative residue of \(v\) modulo \(m\). We write \(v_p(n)\) for the \(p\)-adic valuation and \(\odd(n)=n/2^{v_2(n)}\) for the odd part. The symbols \(\log\) and \(\log_2\) denote natural and base-\(2\) logarithms, respectively. Divisors, steps and quotients are positive integers unless indicated otherwise. Levels are numbered from \(0\).

The length \(N\) counts coefficients, \(R(P)\) bounds both terms of each reduced ratio of incomparable steps in a single polynomial, and \(B\) is fixed before we choose a shortest counterexample subject to the quotient bound. For instance, \(d=12\) and \(e=18\) give directed quotients \(3\) and \(2\). Multiplying both steps by the same positive integer leaves these quotients unchanged.

\section{Step coordinates and an identity modulo eight}\label{normal}
\subsection{Integer exponents and divisibility chains}
\begin{lemma}[Step representation and block factorization]\label{lem:norm}
Every normalized cyclotomic Littlewood polynomial has a unique representation \eqref{eq:1}. It is standard if and only if \(\mathcal D\) is a divisibility chain. If a divisor \(g\) of \(N\) with \(1<g<N\) is comparable to every step, then
\(P=P_1(x)P_2(x^g)\), where \(P_1,P_2\) are cyclotomic Littlewood polynomials of lengths \(g,N/g\), respectively. Each incomparable pair survives in the normalized step set of one of the factors, with its reduced ratio unchanged.
\end{lemma}

\prf Put \(R_q(x)=(1-x^q)/(1+x^q)\). We first show that there are unique integers \(u_q\) such that
\begin{equation*}
 \frac{(1-x)P(x)}{1-x^N}=\prod_{q\mid N}R_q(x)^{u_q}.
\end{equation*}
We need the fact that all roots of \(P\) have order dividing \(2N\). After a possible change of sign, \(P\) is monic. By Kronecker's theorem it is then a product of cyclotomic polynomials. Here is a direct argument for the part of that theorem we use. For each \(k\ge1\), form the monic polynomial whose roots are the \(k\)th powers of the roots of \(P\), counted with multiplicity. Its coefficients are integers, since each is a symmetric polynomial with integer coefficients in the original roots. Their absolute values are bounded by the corresponding binomial coefficients, since all roots have modulus one. Thus only finitely many polynomials arise as \(k\) varies. Each root has only finitely many distinct powers and is nonzero, so it is a root of unity.

Write \(N=2^tM\) with \(M\) odd. Modulo \(2\) we have
\((1-x)P=1-x^N=(1-x^M)^{2^t}\).
For odd \(m\), the reduction of \(\Phi_m\) has the primitive \(m\)th roots of unity as simple roots, since \(x^m-1\) is separable. For \(i\ge1\), the polynomial \(\Phi_{2^im}\) reduces to \(\Phi_m^{2^{i-1}}\). Comparing multiplicities shows that any factor \(\Phi_{2^im}\) of \(P\) has \(m\mid M\) and \(i\le t+1\). In particular, \(\Phi_{2N}\) occurs at most once in \(P\).

With constant terms normalized to \(1\), cyclotomic inversion expresses the left side of the product formula as a product of integer powers of \(1-x^q\) with \(q\mid 2N\). Working down each chain of doublings, use
\(1-x^{2q}=(1-x^q)^2/R_q\)
to eliminate even indices. The remaining product over odd indices is \(1\) modulo \(2\). If any of its exponents were nonzero, choose such an index maximal under divisibility. At a primitive root of that order the product would have a zero or a pole, a contradiction. For uniqueness, compare the least index where two exponent lists differ and use
\(R_q^u=1-2ux^q+O(x^{2q})\).
This uniqueness argument applies to any finite product of integer powers of the \(R_q\).

Our normalization gives \(u_1=0\). The exponent \(u_N\) is the negative of the multiplicity of \(\Phi_{2N}\) in \(P\), so \(u_N\in\{0,-1\}\).
Set \(\epsilon=-u_N\), \(b_q=u_q+\epsilon[q=N]\), and write
\begin{equation*}
 H_0(x)=\frac{(1-x)P(x)}{1-(-1)^\epsilon x^N}
                     =\prod_q R_q(x)^{b_q}.
\end{equation*}
We set unlisted \(b_q\) equal to zero. In particular \(b_1=b_N=0\).
Extend the coefficient sequence by \(A(j)=a_j\) for \(0\le j<N\) and
\(A(n+N)=(-1)^\epsilon A(n)\). Then
\begin{equation*}
 H_0=(1-x)\sum_{n\ge0}A(n)x^n,\qquad
 [A(n)\ne A(n-1)]\equiv\sum_{q\mid n} b_q\pmod2\quad(n\ge1).
\end{equation*}
The congruence follows by comparing the series and the product for \(H_0\) modulo \(4\). Summing the sign changes gives \eqref{eq:1} for the extended sequence at all \(n\ge0\), with \(\mathcal D=\{q:b_q\text{ is odd}\}\). If two step sets differ, their least differing index gives different sign changes there. This proves uniqueness.

In a standard representation the exponent of the \(i\)th sign is the mixed-radix digit
\(\lfloor j/n_{i-1}\rfloor-p_i\lfloor j/n_i\rfloor\).
Hence all internal steps lie on the chain of prefix products. Conversely, refine any divisibility chain to a chain of prefix products with prime successive ratios. Choose the signs in increasing order of \(i\). At \(\lfloor j/n_{i-1}\rfloor\) the new sign has coefficient \(1\), and the contribution of the preceding sign is already known. The final term \(\lfloor j/N\rfloor\) vanishes on the first block of length \(N\).

Suppose \(g\) is comparable to every step. Write \(n=gv+s\) with \(0\le s<g\).
For \(q\mid g\) we have
\(\lfloor n/q\rfloor=(g/q)v+\lfloor s/q\rfloor\),
whereas for \(q=gk>g\) we have \(\lfloor n/q\rfloor=\lfloor v/k\rfloor\).
Thus the coefficient factors into a sign depending only on \(s\) and a sign depending only on \(v\), giving \(P=P_1(x)P_2(x^g)\). Both factors are cyclotomic, since each root of \(P_1\) and each \(g\)th root of a root of \(P_2\) is a root of \(P\). Normalizing the second factor removes the sign with exponent linear in \(v\). The two internal step sets are therefore
\(\{q\in\mathcal D:q<g\}\) and \(\{q/g:q\in\mathcal D,\ q>g\}\).
Steps on opposite sides of \(g\) are comparable, so each incomparable pair stays in one factor.\done

\subsection{A quadratic identity supported on incomparable pairs}
We perform the local calculations over \(\overline{\mathbb F}_2\). Congruences modulo \(4\) or \(8\) are first computed in the ring of formal power series over the integers. Put
\begin{equation*}
 D_q=\frac{x^q}{1+x^q},\quad J_q=\frac{x^q}{1+x^{2q}},\qquad
 F_{q,e}(x)=\sum_{n\ge0}[q\mid n]\lfloor n/e\rfloor x^n .
\end{equation*}
\begin{proposition}\label{prop:mod}
There are finitely supported coefficients \(c_h\in\mathbb F_2\) such that
\begin{equation}\label{eq:3}
 \sum_{\{q,e\}\ {\text{incomparable}}}
       (F_{q,e}+F_{e,q}+D_{[q,e]}+D_qD_e)=\sum_h c_h J_h,
                 \qquad c_h\in\mathbb F_2 .
\end{equation}
The sum on the left counts each unordered incomparable pair in \(\mathcal D\) once.
\end{proposition}
\prf Write \(\delta_q=[q\in\mathcal D]\), \(b_q=\delta_q+2h_q\), and \(f_q(n)=[\lfloor n/q\rfloor]_2\). The two representations give
\begin{equation*}
 \begin{aligned}
 A(n)&=\prod_{q\in\mathcal D}(1-2f_q(n)),\qquad 
 (1-x)\sum_{n\ge0} f_q(n)x^n=\frac{x^q}{1+x^q},\\
 R_q^{b_q}&\equiv
 \left(1-2\delta_q\frac{x^q}{1+x^q}\right)
 \left(1-4h_q\frac{x^q}{(1+x^q)^2}\right)\pmod8 .
 \end{aligned}
\end{equation*}
The last congruence follows from \(R_q^2=1-4x^q/(1+x^q)^2\) and holds for negative exponents as well. Compare the two expressions for \(H_0\), cancel the constant and linear terms, divide by \(4\), and reduce modulo \(2\). For \(n\ge1\), the quadratic terms on the series side are given by
\begin{equation*}
 f_q(n)f_e(n)+f_q(n-1)f_e(n-1)
 \equiv [q\mid n]f_e(n)+[e\mid n]f_q(n)+[[q,e]\mid n]\pmod2 .
\end{equation*}
The product side contributes \(D_qD_e\) and the single-index corrections \(h_q J_q\). Suppose \(q\mid e\). If \(n\ge1\) and \(q\mid n\), the number of positive integer solutions to \(qi+ej=n\) is \(\lfloor(n-1)/e\rfloor\). This differs from \(\lfloor n/e\rfloor\) by \([e\mid n]\), so the contribution of this comparable pair reduces to \([e/q\text{ is odd}]J_e\). All terms vanish when \(q\nmid n\), and all constant terms vanish as well. Moving the contributions of comparable pairs to the right gives \eqref{eq:3}.\done

Set \(r=[q,e]/q\) and \(\beta=[q,e]/e\), so that \((r,\beta)=1\). At \(n=kq\) we have \(\lfloor n/e\rfloor=\lfloor k\beta/r\rfloor\). Summing from the first index at which each integer threshold is reached gives
\begin{equation}\label{eq:4}
 F_{q,e}(x)=\frac1{1+y}\sum_{j\ge1}y^{\lceil jr/\beta\rceil}=
        \frac{\sum_{s=1}^{\beta} y^{\lceil sr/\beta\rceil}}
                   {(1+y)(1+y^r)},\qquad y=x^q .
\end{equation}
Consider a quotient ring in which \(y^r=1\) and \(1+y\) is invertible. Cancel the denominator factor \(1+y^r\) in \((1+y^r)F_{q,e}\) using \eqref{eq:4} before passing to this ring. The image is \(1/(1+y^{1/\beta})\), where the exponent \(1/\beta\) denotes the inverse of \(\beta\) modulo \(r\). Indeed, the integers \(\beta\lceil sr/\beta\rceil-sr\) run through \(0,\ldots,\beta-1\), so the numerator is a geometric sum with ratio \(y^{1/\beta}\). We will use this quotient-ring calculation near multiple roots.

\section{Two-sided estimates for mixed differences}\label{dual}
Suppose, for a contradiction, that \(R=R(P)>R_0\). From now through the end of Section~\ref{count}, put \(T_0=R^{10^{-6}}\). The lemma in this section involves only an auxiliary modulus \(m\) and a finite set of positive integer indices. It gives simultaneous bounds on the sum of a set of divisors and the sum of their complementary divisors.

\subsection{Local data and constants}
Let \(\alpha>1\) be odd. Write \(\Delta_\alpha\) for any mixed difference in the highest digits on the group of units modulo \(\alpha\). In each prime-power coordinate \(p^v\parallel\alpha\), choose two distinct units that agree modulo \(p^{v-1}\). Combine these choices by the Chinese remainder theorem to form the corners of a box, and sum the values of the function over all its corners. In characteristic \(2\), subtraction coincides with addition. For a function of a primitive \(\alpha\)th root \(Z\), we take the mixed difference in the unit exponent of \(Z\) relative to a fixed primitive root. Put
\begin{equation*}
 H(Y)=\frac1{1+Y},\qquad F(Y)=\frac{Y}{(1+Y)^2},\qquad
 \mathcal U(\alpha)=\prod_{p\parallel\alpha}(p-2)
                   \prod_{p^v\parallel\alpha,\ v>1}\varphi(p^v).
\end{equation*}
For \(m>1\) with \(m\not\equiv2\pmod4\), define a vector \(V_n\) whenever \((n,m)=1\). For each \(m\) we use the same ordering of the coordinates for all \(n\).
\begin{itemize}[label=\textcolor{sea}{\small$\bullet$}]
\item If \(m=\alpha>1\) is odd, the entries of \(V_n\) are all the mixed differences \(\Delta_\alpha\) of \(H(Z^n)\).
\item If \(m=2^\lambda\alpha,\ \lambda\ge2\), with \(\alpha>1\) odd, put \(L=2^{\lambda-1}\). The entries of \(V_n\) are all the mixed differences \(\Delta_\alpha\) of \(F((ZT)^n)\), taken modulo \((T-1)^L\).
\item If \(m=2^\lambda,\ \lambda\ge2\), again put \(L=2^{\lambda-1}\). The entries of \(V_n\) are all the Laurent coefficients of \(F(T^n)\) at \(T=1\) of orders below \(L-2\), including those of negative order.
\end{itemize}

Multiplying all indices by the same integer coprime to \(m\) preserves the vanishing of a sum of these vectors. Indeed, multiplication by a unit permutes the mixed differences. In the last two cases we also use the fact that raising \(T\) to an odd power gives an invertible change of variable near \(T=1\). The same conclusion holds for division by a common factor.
Vanishing here requires all mixed differences to vanish simultaneously. For odd moduli we also have \(V_{2n}=V_n^2\), where the square is taken coordinatewise.

Let \(\tau(n)\) denote the number of divisors of \(n\) and \(\omega(n)\) the number of its distinct prime factors. We shall use the bounds
\begin{equation}\label{eq:5}
 10^6(1+\log R)^5\le T_0,\qquad
       \tau(n)\,1000^{\omega(n)}\le T_0^{1/2}
                        \quad(1\le n\le R^{10}).
\end{equation}
Put \(X=\log R\). Since \(\log X>10^{11}\), the first bound is immediate. For each prime \(p\le\sqrt X\), bound the corresponding factor by \(1000(1+10X/\log2)\). The sum of the exponents of the larger primes is at most \(20X/\log X\), and the factor contributed by each \(p^j\) is at most \(2000^j\). Thus
\begin{equation*}
 \log(\tau(n)1000^{\omega(n)})
 \le\sqrt X\log(1000(1+10X/\log2))+\frac{20X\log2000}{\log X}
 <5\cdot10^{-7}X.
\end{equation*}

\begin{lemma}[Two-sided estimate]\label{lem:dual}
Let \(m\le R\) be a modulus as above, and let \(E\) be a nonempty finite set of distinct positive integers coprime to \(m\). If \(\sum_{n\in E}V_n=0\), then
\begin{equation}\label{eq:6}
 m\le T_0\sum_{n\in E} n,\qquad
  m\le T_0\sum_{n\in E} g/n.
\end{equation}
The second bound holds for every positive integer \(g\) such that \(n\mid g\) for all \(n\in E\), \((g,m)=1\), and \(\max_{n\in E}g/n\le 4R\). There is no restriction on the size of \(g\) itself.
\end{lemma}

\subsection{Bounding the sum of the indices by counting zeros and poles}
\prf First suppose that \(\alpha>1\). Let \(P_*(Y)\) be \(\sum_{n\in E} H(Y^n)\) or \(\sum_{n\in E}F(Y^n)\), as appropriate. For each \(p\mid\alpha\), fix a primitive \(p\)th root \(\eta_p\) and set
\begin{equation*}
 J(Y)=\sum_{S\subseteq\{p:p\mid\alpha\}}
                          P_*\Big(Y\prod_{p\in S}\eta_p\Big).
\end{equation*}
There are \(\mathcal U(\alpha)\) choices of \(Z\) for which all the corners are primitive \(\alpha\)th roots. Indeed, in each coordinate with \(p\parallel\alpha\) we must avoid two residue classes, whereas in the higher prime-power coordinates the shifts preserve the units. Each such \(Z\) is a zero of \(J\) of multiplicity at least one. In the case of \(F\), the multiplicity is at least \(L\), since \(J(ZT)=0\bmod (T-1)^L\).

The function \(J\) vanishes at both \(0\) and infinity and is not identically zero. In fact, for \(n_*=\min E\), the coefficient of the lowest positive power in its expansion at \(0\) is precisely \(\prod_{p\mid\alpha}(1+\eta_p^{n_*})\ne0\). At each corner the summands have a common denominator of degree at most \(2\sum n\). Consequently,
\begin{equation*}
 L'\mathcal U(\alpha)+2\le2^{\omega(\alpha)+1}\sum n,
\end{equation*}
where \(L'=1\) for odd moduli and \(L'=L\) for even moduli. Since \(\alpha\le3^{\omega(\alpha)}\mathcal U(\alpha)\), we obtain \(m\le4\cdot6^{\omega(\alpha)}\sum n\), and \eqref{eq:5} gives the desired bound. If \(\alpha=1\), take \(P_*(Y)=\sum_n F(Y^n)\) directly. Its lowest positive power has nonzero coefficient, so it is not identically zero. It vanishes to order at least \(L-2\) at \(1\) and has a zero at each of \(0\) and infinity. Thus \(L\le2\sum n\). This proves the first bound.

\subsection{Complementary divisors and the finite Fourier transform}
Write \(k=g/n\) and let \(K\) be the largest of these \(k\). First suppose that \(\alpha>1\), taking \(L=1\) for odd moduli. Replace \(Z\) by \(Z^{1/g}\) and, when \(L\ge2\), simultaneously replace \(T\) by \(T^{1/g}\). Exponents of \(Z\) are taken modulo \(\alpha\), and those of \(T\) modulo \(L\), since \(T^L-1=(T-1)^L\) in characteristic \(2\).
After this substitution each exponent \(n\) becomes \(1/k\), with \(k\) still coprime to \(m\). Fix an odd residue class \(w\bmod 2L\). We claim that the function
\begin{equation}\label{eq:7}
 f(u)=\sum_k\lfloor ku/(L\alpha)\rfloor\bmod2
\end{equation}
has vanishing mixed differences in the highest digits on the units modulo \(\alpha\). Here, for each \(z\bmod\alpha\), we take \(u\equiv z\bmod\alpha,\ u\equiv w\bmod2L\). Since \(f\) has period \(2L\alpha\), this defines a function on all residue classes modulo \(\alpha\).

\step{Fourier invariance of the vanishing condition.}
Fix a primitive \(\alpha\)th root \(\zeta\) and put \(\widehat G(v)=\sum_z G(z)\zeta^{zv}\).
Let \(\pi_p\) denote reduction modulo \(\alpha/p\). The space of functions whose mixed differences vanish on the units is precisely
\begin{equation*}
 \sum_{p\mid\alpha}\big(
 \{B\circ\pi_p\}+\{C:\operatorname{supp}C\subset p\mathbb Z/\alpha\mathbb Z\}\big).
\end{equation*}
Every function on the right has vanishing mixed differences on the units. Conversely, in each prime-power coordinate of the unit group, choose a base unit for each fixed choice of the lower digits. Let \(P_p\) replace the highest digit by that of the base unit. These operators commute. The vanishing of the mixed differences gives
\(\prod_{p\mid\alpha}(1+P_p)G=0\)
on the unit group. In the expansion, every term other than \(G\) is independent of at least one highest digit. It is therefore the restriction of a pullback by the corresponding \(\pi_p\), where we first extend the function on the image by zero. The remainder is supported on nonunits. Assigning each point of its support to a prime divisor of that point and of \(\alpha\) gives the stated decomposition.

Summing a pullback over the fibers of \(\pi_p\) shows that its Fourier transform is supported on multiples of \(p\). Conversely, the transform of a function supported on multiples of \(p\) is invariant under translation by \(\alpha/p\). Since \(\widehat{\widehat G}(z)=G(-z)\), the mixed differences vanish on the units for \(G\) if and only if they do so for its transform.

\step{The transform of the floor functions.}
Put \(\rho_\alpha(v)=[v]_\alpha\bmod2\). At a primitive root \(Z\) we have \(\sum_v\rho_\alpha(v) Z^v=H(Z)\). For \(u\equiv w\bmod 2L\), each summand in \eqref{eq:7} differs by a constant from
\(\rho_\alpha((ku-[kw]_L)/L)\). Indeed, put \(r=[kw]_L,\ h=(ku-r)/L\). Then the parity of \(h\) is fixed, and \(\lfloor ku/(L\alpha)\rfloor=\lfloor h/\alpha\rfloor\equiv h+[h]_\alpha\bmod2\). This holds also for negative \(u\). In the Fourier transform, change variables to \(h\), using \(u\equiv(Lh+r)/k\bmod\alpha\) in the exponent. The constant term vanishes at unit frequencies. To prove the claim about \eqref{eq:7}, it therefore suffices to show that
\begin{equation*}
 \Delta_\alpha\sum_k
                    \frac{Z^{[kw]_L/k}}{1+Z^{L/k}}=0.
\end{equation*}
For \(L=1\) this is exactly the hypothesis. For \(L\ge2\) we use
\begin{equation*}
 H((ZT)^{1/k})=
        \frac{\sum_{j=0}^{L-1} Z^{j/k}T^{j/k}}{1+Z^{L/k}}.
\end{equation*}
Since \(L\) is even, \(T\,d/dT\) is well defined on the quotient ring modulo \(T^L-1\). Applied to the left-hand side it gives \(F((ZT)^{1/k})\). On the right only the odd powers remain, and \(j\mapsto[j/k]_L\) permutes the residue classes modulo \(L\) while preserving parity. Thus in the basis \(1,T,\dots,T^{L-1}\), the power \(T^{[w]_L}\) corresponds precisely to \(j=[kw]_L\). Reading off this coefficient in the assumed vanishing relation proves the claim about the mixed differences of \eqref{eq:7}.

\subsection{Isolating a single jump}
Write \(s=\omega(\alpha),\ J_0=4\cdot9^s,\ \delta=J_0/(L\alpha)\). We shall prove that
\begin{equation}\label{eq:8}
 L\alpha\le 8\cdot36^s\,2^{\omega(K)}\sum_k k.
\end{equation}
Suppose otherwise. Choose \(c\) uniformly among the units modulo \(K\), taking \(0\) if \(K=1\). Independently, for each \(p\mid\alpha\) choose \(t_p\) uniformly from \(\{1,\ldots,p-1\}\). For each subset \(S\) of these primes put \(v_S=\sum_{p\in S}2t_p/p\). For each pair \((k,S)\) other than \((K,\varnothing)\), the random variable
\begin{equation*}
 k(c/K+v_S)\pmod1
\end{equation*}
is uniformly distributed over reduced fractions modulo \(1\) of exact denominator \(D=(K/(k,K))\prod_{p\in S}p>1\). Here we use the surjectivity of reduction of units to a divisor of the modulus and the fact that \((2kK,\alpha)=1\). The probability that its distance to the nearest integer is at most \(k\delta\) is bounded by \(2k\delta D/\varphi(D)\le 2k\delta\,2^{\omega(K)+s}\). The numerator cannot be zero, so at each end we start counting at \(1\).
Taking the union over the corners and over \(k\), we find that the probability of at least one such event is at most
\begin{equation*}
 2^s\cdot 2\delta\cdot 2^{\omega(K)+s}\sum_k k
  =\frac{8\cdot36^s 2^{\omega(K)}\sum_k k}{L\alpha}<1.
\end{equation*}
Fix a choice for which none of these events occurs. This argument requires no independence among the events.

On either side of \(L\alpha c/K\) choose an odd integer \(u_\pm\) at distance strictly less than \(J_0\) from it, so that all \(u_\pm+L\alpha v_S\) are coprime to \(\alpha\). For each \(p\mid\alpha\) this requires avoiding only \(b_p\le2\) residue classes. In any open interval of length \(J_0\), inclusion--exclusion bounds the number of admissible integers from below by
\begin{equation*}
 \frac{J_0}2\prod_{p\mid\alpha}(1-b_p/p)-\prod_{p\mid\alpha}(1+b_p)
                   \ \ge\ \frac{J_0}2\,3^{-s}-3^s>0.
\end{equation*}
The counting error in each term of inclusion--exclusion is at most \(1\), since imposing the parity condition still leaves a single arithmetic progression. At each endpoint, all the shifts \(L\alpha v_S\) are multiples of \(2L\), and the nontrivial shift in each coordinate changes precisely the highest digit. Thus the sum over the corners vanishes at each endpoint, even though the endpoints need not agree modulo \(2L\). Yet as we pass from the left endpoint to the right, only the term with \(k=K\) at the empty-set corner crosses an integer, namely \(c\), and it does so exactly once. Indeed, \(K\delta<1\) and our choice excludes all the other crossings. The two sums therefore differ by \(1\), a contradiction. The second bound in \eqref{eq:6} now follows from \eqref{eq:5}, \eqref{eq:8}, \((\alpha,K)=1\), and \(\alpha K\le4R^2\).

\subsection{Moduli that are powers of two}
Finally suppose that \(m=2^\lambda=2L\) with \(L\ge4\). The case \(L=2\) is immediate. All the complementary divisors \(k=g/n\) are now odd. Let \(c_k\) be a positive odd inverse of \(k\) modulo \(2L\). Replacing \(T\) by \(T^{1/g}\) and reducing the exponents modulo \(2L\), we obtain
\begin{equation*}
 \sum_k F(T^{c_k})=O((T-1)^{L-2}).
\end{equation*}
Here we may take \(1/g\) to be an inverse modulo \(2L\). Changing an exponent by a multiple of \(2L\) introduces errors of order at least \(2L\) in the numerator and \(4L\) in the denominator. Since the denominator has only a double zero, this reduction is valid.

The coefficient of the double pole shows that the number of terms is even. Writing \(w=T-1\), we have
\begin{equation*}
 w^L F(T^{c_k})=
          \frac{1+T^L}{1+T^{c_k L}}
                   \sum_{0<j<L,\ j\ {\rm odd}} T^{c_k j}.
\end{equation*}
The ratio is \(1+O(w^L)\) and the sum is \(O(w^{L-2})\), so we may replace the ratio by \(1\) modulo \(w^{2L-2}\). Put \(u=[c_k j]_L\). Then
\begin{equation*}
 T^{c_k j}\equiv T^u(1+\lfloor ku/L\rfloor w^L)
                                            \pmod {w^{2L}}.
\end{equation*}
Indeed, write \(c_kj=u+hL,\ ku=j+aL\). Since \(kc_kj\equiv j\bmod 2L\) and \(k\) is odd, we have \(h\equiv a\bmod2\). On summation, the terms \(T^u\) cancel. Dividing by \(w^L\), we find that \(\sum_{0<u<L,\ u\ {\rm odd}} T^u\sum_k\lfloor ku/L\rfloor\) is divisible by \((T-1)^{L-2}\). This polynomial has degree less than \(L\) and zero constant term, so it is either zero or \(T(T-1)^{L-2}\). Thus the sum of the floor functions has constant parity for odd \(u\) in the indicated range. Since the number of terms is even, this extends to all odd \(u\).

Let \(b=L/4\). Repeated squaring gives \(v_2(5^{2^i}-1)=i+2\), whence
\(5^b\equiv1+L\bmod 2L\). Every odd residue modulo \(L\) has a unique representation \(\pm 5^i,\ 0\le i<b\), since \(5\) has order \(b\) and all its powers are \(1\) modulo \(4\). Put \(f(t)=[\lfloor5^t/L\rfloor]_2\). Then \(f(t+b)=f(t)+1\) in \(\mathbb F_2\). If \(k\equiv\sigma5^i+\delta L\bmod 2L,\ \sigma=\pm1\), then
\begin{equation*}
 \lfloor k5^t/L\rfloor\equiv f(t+i)+\delta+[\sigma=-1]\pmod2,
 \qquad t\ge0,
\end{equation*}
since \(5^{t+i}/L\) is not an integer. Take \(u=5^t\) and difference the resulting sums at consecutive values of \(t\). The function \(g_1(t)=f(t+1)+f(t)\) has period \(b\) and sum \(1\) over a period. Its cyclic shifts are linearly independent, since the associated polynomial is nonzero at \(1\) and hence invertible modulo \(X^b-1=(X-1)^b\). It follows that each residue class up to sign occurs an even number of times. If \(K<L/2\), all the \(k\) lie in distinct classes up to sign, a contradiction. Thus \(K\ge m/4\), proving the second bound.\done

\section{Local equations for maximal quotients}\label{local}
We now isolate in \eqref{eq:3} all contributions with a given directed quotient. Mixed differences in the highest digits separate the contributions at odd primes, while the orders of the poles separate them at \(2\). Together these operations recover precisely the local data needed for Lemma~\ref{lem:dual}.

A directed quotient \(r\) of an incomparable pair is \emph{maximal under divisibility} if no other quotient is a proper multiple of \(r\). Throughout this section assume that \(r\) is maximal under divisibility and that either \(r\) is odd or \(4\mid r\). Take \(m=r\) in the notation of Section~3. Fix an ordered pair giving rise to \(r\), and let \(a\) be the largest divisor of its first step supported on the primes dividing \(r\). Thus, if the first step is \(q_0\), then \(a=\prod_{p\mid r}p^{v_p(q_0)}\). Put
\begin{equation*}
 Q=\{u:(u,r)=1,\ au\in\mathcal D\},\qquad
     B=\{v:(v,r)=1,\ arv\in\mathcal D\}.
\end{equation*}
The original ordered pair has the form \(au,arv\), with \(v\mid u,\ v<u\). For every \(u\in Q,v\in B\) we have either \(u\mid v\) or \(v\mid u\). Otherwise \(au,arv\) would be incomparable with directed quotient \(rv/(u,v)\), a proper multiple of \(r\). Join \(u\) to \(v\) by an edge whenever \(v\mid u,\ v<u\).

\begin{lemma}[An equation at each index]\label{lem:edge}
For every \(z\) coprime to \(r\) we have
\begin{equation}\label{eq:9}
 [z\in Q]\sum_{v\in B,\ v\mid z,\ v<z}V_v+
     [z\in B]\sum_{u\in Q,\ z\mid u,\ u>z}V_u=0.
\end{equation}
\end{lemma}

\subsection{Odd quotients and lifts of the highest digits}
\prf Suppose that \(r\) is odd. Take any odd \(s\) coprime to \(r\) and put \(M=ars\). In \eqref{eq:3} substitute \(x=\zeta(1+t)\), where \(\zeta\) is a primitive \(M\)th root. Choose \(\zeta^{as}=Z^s\), where \(Z\) is a primitive \(r\)th root, and take mixed differences in the unit exponents modulo \(r\). Specifically, in each coordinate \(p^c\parallel r\), choose two distinct units that agree modulo \(p^{c-1}\). Lift the choices consistently, coordinate by coordinate, to units modulo \(M\), keeping the remaining coordinates fixed. Surjectivity of reduction and \((s,r)=1\) ensure that we can realize every mixed difference in \(Z\). We consider only Laurent coefficients of negative order.

To specify the lifts in a form that covers both cases, write \(M=a_o\alpha s,\ a=2^i a_o\), taking \(i=0,\alpha=r\) here. Fix a primitive \(M\)th root \(\xi\) and put \(Z_*=(\xi^{as})^{s^{-1}\bmod\alpha}\). For each \(p^c\parallel\alpha\), let \(d=v_p(a_o)\) and fix lifts of the two units to units modulo \(p^{c+d}\). Fix one unit in each remaining prime-power coordinate. For each corner combine the coordinates to obtain \(k\), and put \(\zeta=\xi^k,\ Z=Z_*^k\). If \(v_p(M/(M,q))<c\), the exponents at two corners differing only in this coordinate differ by a multiple of \(p^{c-1}\) and of the full prime powers in all other coordinates. Hence \(\zeta^q\) has the same value at the two corners. The mixed difference therefore annihilates every series whose dependence on the corner is through \(\zeta^q\) alone. We use the same lifts in Section~4.2 when \(\alpha>1\).

The terms involving a single index are \(J_h\) and \(D_{[q,e]}\). Whenever they have a pole, they are invariant under these rotations. The same is true of the entire expression in \eqref{eq:4} if \(M\mid q\). For any remaining floor-function term to contribute, we must have
\begin{equation*}
 M\mid[q,e],\qquad r\mid M/(M,q).
\end{equation*}
The first condition is necessary for the denominator to vanish. The second follows because the order of \(\zeta^q\) must have sufficiently high valuation at every selected prime to detect the highest digit. Since \(M/(M,q)=[M,q]/q\mid[q,e]/q\), we have \(r\mid[q,e]/q\). Maximality under divisibility forces equality. Thus \(as\mid q\), while at each prime dividing \(r\) the valuation of \(q\) is at most that of \(a\). Hence \(q=au,\ e=arv\) correspond to an edge as above, with \(s\mid u\).

Let \(i=v_2(u),\ j=v_2(v)\le i\). When \(s\mid u\), we have \(\zeta^{au}=Z^u\). The principal part of \eqref{eq:4} is exactly
\begin{equation*}
 t^{-2^i}H(Z^v).
\end{equation*}
Indeed, \(1+x^{[q,e]}\) has leading term \(t^{2^i}\). Once this denominator factor is removed, the constant term of the remaining regular factor follows from the geometric sum after \eqref{eq:4}, since \(\beta=u/v\) is coprime to \(r\). The entire expression involves only powers of \(t^{2^i}\), so there are no other negative powers.

For \(D_qD_e\) we need only consider the case in which exactly one index, say \(e\), is divisible by \(M\). We still require \(r\mid M/(M,q)\), giving the same family of edges, now with \(s\mid v\). In this case \(D_e\) has principal part \(t^{-2^j}\), while \(D_q\) has constant term \(1+H(Z^u)\) and all its remaining terms have order at least \(2^i\). The mixed difference removes the constant \(1\), leaving precisely the contribution \(V_u\) at \(t^{-2^j}\).

Taking the coefficient of \(t^{-2^b}\), we obtain
\begin{equation*}
 \sum_{(u,v)\ {\text{an edge}}}
       \big([v_2(u)=b][s\mid u]V_v+[v_2(v)=b][s\mid v]V_u\big)=0.
\end{equation*}
Inversion over odd multiples of \(s\) gives \eqref{eq:9} for every \(z=2^b s\). Indeed, for fixed \(b\) the left-hand side sums the rows at dyadic level \(b\) whose indices have odd part divisible by \(s\). The support is finite, so we can recover the rows by subtraction in descending order.

\subsection{Projection and differentiation for quotients divisible by four}
Write \(r=2^\lambda\alpha,\ L=2^{\lambda-1},\ a=2^i a_o,\ b=i+\lambda\), where \(\alpha,a_o\) are odd. For any \(s\) coprime to \(r\), put
\begin{equation*}
 \Lambda=ars=2^b M,\qquad M=a_o\alpha s.
\end{equation*}
Multiply \eqref{eq:3} by \(1+x^\Lambda\) and substitute \(x=\zeta(1+t)\), where \(\zeta\) is a primitive \(M\)th root. If \(\alpha>1\), choose \(\zeta^{as}=Z^s\) as in the preceding subsection and apply \(\Delta_\alpha\). If \(\alpha=1\), set \(Z=1\) and take no differences. Apply to the product the linear projection
\begin{equation*}
 \Pi_i\Big(\sum_j c_jt^j\Big)=\sum_h c_{2^ih}w^h,\qquad
  \ord_w\Pi_i G\ge\Big\lceil\frac{\ord_t G}{2^i}\Big\rceil,
\end{equation*}
followed by the operator \((1+w)d/dw\). After differentiation, discard terms of order \(O(w^L)\) when \(\alpha>1\), and of order \(O(w^{L-2})\) when \(\alpha=1\).

Since the projection is not multiplicative in general, we first estimate the order of each product as a whole. A term of order \(O(w^L)\) remains \(O(w^L)\) after differentiation because \(L\) is even. A term of order \(O(w^{L-1})\) becomes \(O(w^{L-2})\).
\begin{itemize}[label=\textcolor{sea}{\small$\bullet$}]
\item If the index of a single-index term has \(2\)-adic valuation greater than \(i\), the product after projection contains only even powers of \(w\) and is annihilated by differentiation. Otherwise the original pole has order at most \(2^{i+1}\le2^{b-1}\). The multiplier has a zero of order \(2^b\), so the projected product is \(O(w^L)\).
\item For \(F_{q,e}\), if \(v_2(q)>i\), again only even powers of \(w\) occur. Suppose \(v_2(q)\le i\). If \(\Lambda\nmid[q,e]\), the two denominator factors in \eqref{eq:4} vanish to orders at most \(2^i,2^{b-1}\), respectively, at the point in question. After multiplication and projection the result is \(O(w^{L-1})\). When \(\alpha>1\), a zero of the first denominator factor implies \(M\mid q\), so the mixed difference annihilates the entire term. All remaining terms in this case are \(O(w^L)\).
\item For \(D_qD_e\), differentiation gives zero if both indices have \(2\)-adic valuation greater than \(i\). Otherwise we may suppose \(v_2(q)\le i\). If \(\Lambda\nmid e\), the original pole orders of the two factors are at most \(2^i,2^{b-1}\), respectively. When \(\alpha>1\) and both factors have poles, the mixed difference annihilates the product. When \(\alpha>1\) and at most one factor has a pole, the original pole order is at most \(2^{b-1}\), so multiplication and projection give \(O(w^L)\). When \(\alpha=1\), we take no mixed difference. Multiplication and projection give \(O(w^{L-1})\), which becomes \(O(w^{L-2})\) after differentiation. We thus obtain the same error bounds as in the preceding case.
\end{itemize}

Consequently, a contribution from \(F_{q,e}\) requires \(\Lambda\mid[q,e]\), and one from the convolution term requires \(\Lambda\mid e\). Both require \(v_2(q)\le i\) and \(\alpha\mid M/(M,q)\), the latter being automatic when \(\alpha=1\). Hence \(r\mid[q,e]/q\), and once again equality is forced. The divisibility \(as\mid q\) and the upper bounds on the valuations in the individual coordinates again select precisely the edges \(q=au,\ e=arv\), with \(s\mid u\) for the floor-function term and \(s\mid v\) for the convolution term. In the latter case exactly one endpoint has valuation at most \(i\).

The surviving terms have \(v_2(q)=i\), and all their exponents are multiples of \(2^i\). On these terms the projection is simply the change of variable \(w=t^{2^i}\). Put \(T=(1+w)^{a_o}\), an invertible change of local variable at \(T=1\). Since \(s\mid u\) in both cases, we have \(x^{au}=(ZT)^u\). For \(l=u\) or \(v\) with \(s\mid l\), we have
\begin{equation*}
 \frac{1+x^\Lambda}{1+x^{arl}}=1+O(w^{2L})
\end{equation*}
because \(l/s\) is odd. For the floor-function term put \(Y=(ZT)^v,\ \beta=u/v\). We need only \(Y^\beta=(ZT)^u\), without assuming \(s\mid v\). After removing the denominator factor just treated, the remaining factor in \eqref{eq:4} is
\begin{equation*}
 \frac{\sum_{j=1}^{\beta}Y^{\beta\lceil jr/\beta\rceil}}{1+Y^\beta}
              =H(Y)+\frac{O(w^{2L})}{1+Y^\beta}.
\end{equation*}
Here \(Y^r=1+O(w^{2L})\), and subtracting \(jr\) from the corresponding exponents gives a permutation of \(0,\ldots,\beta-1\). The denominator has at most a simple zero, which can occur only when \(\alpha=1\). In the convolution term the product of \(D_e\) and the multiplier is \(1+O(w^{2L})\), leaving \(D_q=1+H((ZT)^u)\).

Put \(\delta=[\alpha=1]\). Before differentiation the two main terms are therefore \(H((ZT)^v)\) and \(1+H((ZT)^u)\), respectively, both with error \(O(w^{2L-\delta})\). Since \(a_o,u,v\) are odd, differentiation gives \(F((ZT)^v)\) and \(F((ZT)^u)\), with errors of order at least \(2L-\delta-1\). This suffices for both truncations. We obtain
\begin{equation*}
 \sum_{(u,v)\ {\text{an edge}}}
                         ([s\mid u]V_v+[s\mid v]V_u)=0.
\end{equation*}
Inverting over multiples of \(s\) as before gives \eqref{eq:9}.\done

\section{Two families of steps from the local equations}\label{extract}
We treat the two choices of quotient needed in the counting argument together. Let \(h=0\) or \(60\) and put \(D=T_0^{h+5}\).

\begin{itemize}[label=\textcolor{sea}{\small$\bullet$}]
\item For \(h=0\), take \(r=R\).
\item For \(h=60\), suppose that some directed quotient has odd part \(v\ge R/T_0^{60}\). Among the odd parts of all directed quotients, choose an \(\alpha\) divisible by \(v\) and maximal under divisibility. Then take \(r\) to be the largest quotient with odd part \(\alpha\).
\end{itemize}

In either case \(R\ge r\ge R/T_0^h\), and \(r\) is maximal under divisibility. If \(r=2\alpha\) with \(\alpha\) odd, then \(\alpha\) is maximal under divisibility among the odd parts, and no quotient with odd part \(\alpha\) is divisible by \(4\). For the first choice, these assertions follow from \(3\alpha>R\). Set \(c=2\) if \(2\parallel r\) and \(c=1\) otherwise, and put \(m=r/c\). For the second choice, the odd part of \(m\) is precisely the chosen \(\alpha\).

\begin{lemma}[Two families of steps for the counting argument]\label{lem:pair}
Put \(E=D^6\). There exist a positive integer \(P_0\) and two index sets \(\mathcal N,\mathcal K\) such that
\begin{equation}\label{eq:10}
 \begin{gathered}
      P_0 n/c\in\mathcal D\quad(n\in\mathcal N),\qquad
      P_0 m/k\in\mathcal D\quad(k\in\mathcal K),\\
      (nk,m)=1,\qquad |\mathcal N|,|\mathcal K|\ \ge\ \sqrt R/E,\\
      \sqrt R/E\le\operatorname{odd}(s)\le s\le E\sqrt R
                    \quad(s\in\mathcal N\cup\mathcal K).
 \end{gathered}
\end{equation}
The condition \((nk,m)=1\) holds for every \(n\in\mathcal N\) and \(k\in\mathcal K\). Each index is counted only once within its set.
\end{lemma}

\subsection{Two vanishing sums when \texorpdfstring{\(c=1\)}{c = 1}}
\prf First suppose that \(c=1\). In the notation of Lemma~\ref{lem:edge}, let \(u_0\) be the least \(u\in Q\) incident to an edge. Put
\begin{equation*}
 Y=\{v\in B:v\mid u_0\},\quad X=\{u\in Q:u\ge u_0\},
          \quad v_0=\min Y,\quad g=\operatorname{lcm}(Y).
\end{equation*}
We have \(v_0<u_0\), and every \(v\in Y\) divides every \(u\in X\). In particular, \(g\mid u\) for all \(u\in X\). We claim that
\begin{equation*}
 \sum_{v\in Y}V_v=0,\qquad
                        \sum_{u\in X}V_u=0.
\end{equation*}
The second identity follows from the equation at \(z=v_0\), since no first endpoint with parameter less than \(u_0\) is incident to an edge. Consider the equation at \(z=u_0\). If \(u_0\in B\), every \(u\in X\setminus\{u_0\}\) is a proper multiple of \(u_0\). By the second identity their contributions sum to \(V_{u_0}\), supplying exactly the term of \(Y\) excluded by the strict inequality. If \(u_0\notin B\), the equation already gives the first identity.

Set \(P_0=ag,\ K=g/v_0\), and take \(n=u/g,\ k=g/v\). Every \(u\in X\) is joined to \(v_0\), and the directed quotient in the reverse direction satisfies \(u/v_0\le R\). Hence \(K\le R\). Apply the complementary divisor estimate in \eqref{eq:6} to the first identity. In the second identity, divide all indices by \(g\) and apply the first estimate in \eqref{eq:6}. We obtain two sets of positive integers, distinct within each set, satisfying
\begin{equation}\label{eq:11}
 R\le D\sum k,\quad k\le2K,\qquad
       R\le D\sum n,\quad n\le2R/K.
\end{equation}
Both factors of \(2\) in the upper bounds can be omitted in this case. Here and in the next section, we pass from \(m\) to \(R\) using \(m\ge R/(2T_0^h)\) and \(2T_0^{h+1}\le D\).

\subsection{Extracting distinct indices from lower bounds on the sums}
Section~\ref{adjacent} will establish \eqref{eq:11} for \(c=2\) as well, with \(k'\) temporarily in place of \(k\) in the first set. Each \(k'\) corresponds to a step with parameter \(k=k'\) or \(k=k'/2\). Each \(k\) occurs at most twice.

Before this replacement, the indices in each set are distinct. Thus their sums are at most \(4K^2\) and \(4R^2/K^2\), respectively, so
\begin{equation*}
 \frac{\sqrt R}{2\sqrt D}\le K\le 2\sqrt{DR}.
\end{equation*}
Every index is therefore at most \(D\sqrt R\). From each set discard all indices less than \(\sqrt R/(2D^2)\). By distinctness, this decreases each sum by at most \(R/(2D)\), leaving at least \(\sqrt R/(2D^2)\) terms. Now make the replacement described above where necessary and remove repetitions. Each set contains at least \(\sqrt R/(10D^2)\) distinct indices, all in \([\sqrt R/(4D^2),D\sqrt R]\).

Let \(2^l\) be the smallest power of two greater than \(20D^3\). Discarding all indices divisible by \(2^l\) removes at most half of either set. The odd part of every remaining index is at least \(\sqrt R/(160D^5)\). Since \(D\ge160\), these indices satisfy \eqref{eq:10}. It remains to prove \eqref{eq:11} for \(c=2\) and to recover the indices of the corresponding steps.

\section{Quotients of \texorpdfstring{\(2\)}{2}-adic valuation one}\label{adjacent}
Throughout this section \(c=2,\ r=2m\), where \(m>1\) is odd. Fix a pair giving the quotient \(r\). Let \(a\) be the largest divisor of its first step supported on the primes dividing \(m\), and put
\begin{equation*}
 Q=\{u:(u,m)=1,\ au\in\mathcal D\},\qquad
 B=\{v:(v,m)=1,\ amv\in\mathcal D\}.
\end{equation*}
In particular \(a\) is odd. Write \(u=2^i A,\ v=2^j C\) with \(A,C\) odd, and let \(I_A=\{i:2^i A\in Q\},\ J_C=\{j:2^j C\in B\}\). In this section the odd parts and levels of the endpoints refer to the parameters \(u,v\). We use the definition of \(V_n\) for the odd modulus \(m\).

If \(A<C\), then \(u\mid v\), since otherwise the ordered pair \((au,amv)\) would give a quotient whose odd part is a proper multiple of \(m\). If \(A>C\), the steps \(au,amv\) are incomparable. Maximality of the odd part \(m\) forces \(C\mid A\), and \(j\le i+1\) because no quotient with odd part \(m\) is divisible by \(4\). Thus
\begin{equation}\label{eq:12}
 v\mid 2u,\qquad u/v\le u/(u,v)\le R.
\end{equation}
If \(A=C\), the pair is incomparable only when \(i>j\), in which case \eqref{eq:12} again holds. At least one pair has \(A>C\), since a pair giving \(2m\) has \(j=i+1\).

\subsection{Contributions at adjacent dyadic levels}
For each positive odd integer \(Z_0\) and each dyadic level \(b\), we have an equation indexed by \((Z_0,b)\). In each equation, the vector contributions of all incomparable pairs from \(Q\times B\) sum to zero. The following table specifies the equations to which each pair contributes.

\begin{equation}\label{eq:13}
 \renewcommand{\arraystretch}{1.22}\begin{array}{ccc}\toprule
  \text{Condition}&\text{Equation}&\text{Contribution}\\ \midrule
  i\ge j,\ v\mid u,\ v<u &(A,i)&V_v\\
  \text{Same}&(C,j)&V_u\\ \midrule
  A>C,\ j=i+1 &(A,i+1)&V_{v/2}\\
  \text{Same}&(A,i)&V_{v/2}+V_v\\
  \text{Same}&(C,i+1)&V_u\\
  \text{Same}&(C,i)&V_u+V_{2u}
\\ \bottomrule\end{array}
\end{equation}

We follow the argument of Section~4.1. For each odd \(s\) coprime to \(m\), take \(M=ams,\ x=\zeta(1+t),\ \zeta^{as}=Z^s\), and form the mixed difference modulo \(m\). A direction can contribute only if \(m\mid[q,e]/q\). By the maximality conditions in Section~\ref{extract}, the quotient must be \(m\) or \(2m\). Comparing valuations at the primes dividing \(m\) shows that the endpoints have parameters in the present sets \(Q,B\). The floor-function term requires \(s\mid A\), and the convolution term requires \(s\mid C\). For \(i\ge j\) the calculation of Section~4.1 applies unchanged.

Suppose \(j=i+1\). The floor-function term is \(F_{au,amv}\). Put
\begin{equation*}
 w=t^{2^i},\qquad y=x^{au},\qquad \beta=A/C,\qquad
 d\equiv\beta^{-1}\pmod{2m},\quad d>0.
\end{equation*}
When \(s\mid A\), we have
\begin{equation*}
 y=Z^u(1+w)^{aA},\qquad
 1+y^{2m}=1+(1+w^2)^{maA}=w^2+O(w^4).
\end{equation*}
Since \(1+y\) is a unit and \(y^{2m}\equiv1\bmod w^2\), we can use the geometric sum following \eqref{eq:4} in the quotient ring modulo \(w^2\). This gives
\begin{equation*}
 \frac{\sum_{h=1}^{\beta} y^{\lceil 2mh/\beta\rceil}}{1+y}
 \equiv H(y^d)
 \equiv H(Z^{v/2})+wF(Z^{v/2})\pmod {w^2}.
\end{equation*}
The second congruence uses \(ud\equiv v/2\bmod m\) and the fact that \(aAd\) is odd. Since \((1+y^{2m})^{-1}=w^{-2}+O(1)\), the truncation error contributes only nonnegative powers.

When \(s\mid C\), the two factors of the convolution term satisfy
\begin{equation*}
 D_{amv}=w^{-2}+O(1),\qquad
 D_{au}=1+H(Z^u)+wF(Z^u)+O(w^2).
\end{equation*}
The mixed difference removes the constant \(1\). Using \(F(Y)=H(Y)+H(Y^2)\), we read off the coefficient of \(t^{-2^b}\) and apply M\"obius inversion over odd multiples of \(s\). This proves \eqref{eq:13}.

\subsection{Choosing the two index sets}
We call a relation \emph{formally nonempty} if at least one index remains after we combine occurrences of each positive integer index modulo \(2\). Distinct indices are kept separate even when their vectors coincide.

Choose the least positive odd integer \(A\) such that \(I_A\ne\varnothing\) and \(J_C\ne\varnothing\) for some \(C<A\). Put
\begin{equation*}
 X=\{u\in Q:\operatorname{odd}(u)\ge A\},\qquad
   Y=\{v\in B:\operatorname{odd}(v)< A\},\qquad S=\sum_{u\in X}V_u.
\end{equation*}
Both sets are nonempty, and \eqref{eq:12} holds throughout \(X\times Y\). Suppose first that \(S=0\).

Let \(p=\min I_A\), where \(p\) denotes a level. Take \(b=p+1\) if \(J_A\ne\varnothing\) and \(\max J_A=p+1\), and take \(b=p\) otherwise. Every second endpoint with parameter in \(Y\) has level at most \(p+1\). To write out the row \((A,b)\), put
\begin{equation*}
 W_{C,j}=V_{2^j C},\quad
 \mathcal C=\{C<A:J_C\ne\varnothing\},\quad
 X_{>}=\{u\in X:\odd(u)>A\}.
\end{equation*}
By \eqref{eq:13}, the left-hand side of this row is
\begin{equation*}
 \begin{aligned}
 &[b\in I_A]\bigg\{
 \sum_{\substack{j\in J_A\\j<b}}W_{A,j}
 +\sum_{C\in\mathcal C}
 \bigg(\sum_{\substack{j\in J_C\\j\le b}}W_{C,j}
 +[b+1\in J_C](W_{C,b}+W_{C,b+1})\bigg)\bigg\}\\
 &\quad+[b-1\in I_A]\sum_{\substack{C\in\mathcal C\\ b\in J_C}}W_{C,b-1}
 +[b\in J_A]\bigg(S+\sum_{\substack{i\in I_A\\i\le b}} W_{A,i}\bigg)\\
 &\quad+[b+1\in J_A]\sum_{\substack{u\in X_{>}\\v_2(u)=b}}(V_u+V_{2u}).
\end{aligned}
\end{equation*}
When \(b=0\), we omit the term involving \(b-1\). The last term vanishes. Indeed, if \(\max J_A\ge p+2\), then \(b=p\) and every element of \(X_{>}\) has level at least \(p+1\). In every other case \(b+1\notin J_A\).

If \(b\notin J_A\), then \(b=p\). For each smaller odd part \(C\), the equation contains all \(V_{2^j C}\) with \(j\in J_C,\ j\le p\), together with \(V_{2^p C}+V_{2^{p+1} C}\) if \(p+1\in J_C\). Since \(p-1\notin I_A\), the term at the highest level of each nonempty group survives. The terms from second endpoints of odd part \(A\) at lower levels cannot cancel it.

If \(b\in J_A\), the first endpoints with larger odd part and those with odd part \(A\) at higher levels contribute
\begin{equation*}
 S+\sum_{i\in I_A,\ i\le b}V_{2^i A}.
\end{equation*}
Use \(S=0\). If \(b\in I_A\), the surviving term \(V_{2^b A}\) cannot cancel against terms from second endpoints of the same odd part at lower levels. If \(b\notin I_A\), then \(b=p+1\) and \(V_{2^p A}\) survives, since the term with prefactor \([b\in I_A]\) is absent.

In both cases we obtain a formally nonempty relation \(\sum_t V_t=0\). Put
\begin{equation*}
 Y'=Y\cup\{2^j A:j\in J_A,\ j\le b\},\qquad
 g=\operatorname{lcm}(Y'),\qquad K=g/\min Y'.
\end{equation*}

Every surviving index \(t\) satisfies \(t\in Y'\) or \(2t\in Y'\). Indeed, the additional indices \(2^i A\) occur only when \(b\in J_A\). In that case \(p\le i\le b\le p+1\), so each equals \(2^b A\in Y'\) or half that number. Hence \(t\mid g,\ t\ge\min Y'/2\).

For every \(u\in X,\ v\in Y'\), we have \(v\mid2u,\ u/v\le R\). This follows from \eqref{eq:12} whenever \(v\in Y\) or \(\odd(u)>A=\odd(v)\). If \(\odd(u)=\odd(v)=A\), then \(v_2(v)\le p+1\) and \(v_2(u)\ge p\). For \(u>v\), apply \eqref{eq:12} again. For \(u\le v\), both assertions follow directly. Thus \(g\mid2u,\ K\le 2R\).

Set \(P_0=ag,\ k'=g/t,\ n=2u/g\). Then \(k'\le2K\le4R,\ n\le2R/K\). Apply the second estimate in \eqref{eq:6} to \(\sum_t V_t=0\). In \(S=0\), multiply the indices by \(2\), divide them all by \(g\), and apply the first estimate. This gives \eqref{eq:11}. Take \(v=t\) if \(t\in Y'\) and \(v=2t\) otherwise. Then \(k=g/v\) equals \(k'\) or \(k'/2\), and each \(k\) arises from at most the two indices \(v,v/2\). Both \(P_0m/k=amv\) and \(P_0n/2=au\) are steps, and \((nk,m)=1\).

\subsection{Vanishing of the first sum}
If \(Y\) contains at least two distinct odd parts, choose one, say \(C\), that is larger than the least. Then \(I_C=\varnothing\), since otherwise \(C\) and a smaller odd part of a second endpoint would contradict the minimality of \(A\). Consider the equation at \((C,\max J_C)\). Each \(u\in X\) contributes \(V_u\) exactly once, with no additional term. A first endpoint with odd part strictly between \(C\) and \(A\) would also contradict the minimality of \(A\). Thus this equation is precisely \(S=0\).

Suppose now that all elements of \(Y\) have the same odd part \(C\). Write \(I=I_C,\ J=J_C,\ l=\min J,\ H_*=\max J,\ W_i=V_{2^i C}\). By \eqref{eq:13}, at each level \(d\) we have
\begin{equation}\label{eq:14}
 \begin{aligned}
 0={}&[d\in I]\sum_{j\in J,\ j<d}W_j
   +[d\in J]\left(S+\sum_{i\in I,\ i>d} W_i\right)\\
   &+[d+1\in J]\sum_{\substack{u\in X\\ v_2(u)=d}}(V_u+V_{2u}).
 \end{aligned}
\end{equation}
The last term can occur only for \(d=H_*-1\), since every element of \(X\) has level at least \(H_*-1\). For any formally nonempty vanishing sum involving only \(W_l,\ldots,W_f\), divide all indices by \(2^l C\) and apply \eqref{eq:6} to obtain
\begin{equation}\label{eq:15}
 m\le 2T_0\,2^{f-l}.
\end{equation}

\step{Case 1. \(H_*\ge l+2\).}
Taking \(d=l\) gives \(S+\sum_{i\in I,\ i>l} W_i=0\). If \(S\ne0\), we may take \(i_0=\min\{i\in I:i>l\}\). We claim that
\begin{equation*}
 m\le4T_0\,2^{\min(i_0,H_*-1)-l}.
\end{equation*}
If \(i_0\le H_*-2\), take \(d=i_0\). The sum over lower levels contains \(W_l\). If \(i_0\in J\), use the equation at \(d=l\) to eliminate \(S\), leaving exactly one additional term \(W_{i_0}\). The claim follows from \eqref{eq:15}. If \(H_*-1\le i_0\le H_*\), take \(d=H_*\) and eliminate \(S\). When \(H_*\in I\), the highest term \(W_{H_*}\) occurs exactly once. Otherwise only \(W_{H_*-1}\) remains. Finally, if \(i_0>H_*\), take \(d=i_0\) to obtain \(\sum_{j\in J}W_j=0\). In both of these last two cases \eqref{eq:15} again proves the claim.

Return to the equation at \(d=l\). All its indices are distinct and divisible by \(2^{\min(i_0,H_*-1)}C\). Each is at most \(R\,2^l C\) by the bound on the reverse directed quotient for the pair with second parameter \(2^l C\). After division by the common factor, every index is at most \(4T_0 R/m\). These are distinct positive integers, so their sum is at most the square of the largest. Hence \(m\le T_0(4T_0R/m)^2\) by \eqref{eq:6}. Together with \(m\ge R/(2T_0^{60})\), this yields \(R\le128T_0^{183}\), a contradiction.

\step{Case 2. \(H_*\le l+1\).}
If some \(i\in I\) satisfies \(i>H_*\), taking \(d=i\) yields \(\sum_{j\in J}W_j=0\), contrary to \eqref{eq:15}. Otherwise take \(d=H_*\). If \(S\ne0\), the only possibility is \(J=\{l,l+1\},\ l+1\in I,\ S=W_l\). Write
\begin{equation*}
 S_0=\sum_{\substack{u\in X\\v_2(u)=l}}V_u,\qquad
 S_+=\sum_{\substack{u\in X\\v_2(u)>l}}V_u.
\end{equation*}
Since all elements of \(X\) have level at least \(l\), we have \(S=S_0+S_+\). Take \(d=l\) in \eqref{eq:14}. Using \(W_{l+1}=W_l^2=S^2\) and \(V_{2u}=V_u^2\), with squares taken componentwise, gives
\begin{equation}\label{eq:16}
 0=S+W_{l+1}+S_0+S_0^2=S_++S_+^2.
\end{equation}

Reconsider the equation at \((A,b)\) in Section~6.2. If \(b\notin J_A\), the argument is independent of \(S\). If \(b\in J_A\), substituting \(S=W_l\) in place of \(S=0\) leaves the highest term of odd part \(A\) intact, and \(2^l C\in Y\). We thus still have a formally nonempty relation \(\sum_t V_t=0\), with \(t\mid g,\ t\ge\min Y'/2\) for every \(t\).

If the index set of \(S_+\) is nonempty, then \eqref{eq:16} is formally nonempty, since the double of the largest index cannot cancel. After multiplying all indices by \(2\) and dividing by \(g\), the largest index is at most \(4R/K\). By \eqref{eq:6}, \(m\le T_0(4R/K)^2\). On the other hand, the indices \(t\) have only two possible odd parts and lie in \([\min Y'/2,g]\). Thus there are at most \(2(1+\log_2(2K))\) such indices. The second estimate in \eqref{eq:6} gives
\begin{equation*}
 m\le4T_0 K(1+\log_2(2K)),\qquad K\le2R.
\end{equation*}
Since \(K\le2R\), combining the two bounds with \(m\ge R/(2T_0^{60})\) yields
\begin{equation*}
 R\le2048T_0^{183}(1+\log_2(4R))^2.
\end{equation*}
This contradicts \eqref{eq:5} and \(T_0=R^{10^{-6}}\).

If the index set of \(S_+\) is empty, then \(p=l,\ I_A=\{l\}\). Since \(l+1\in I_C\) and \(C<A\), every level in \(J_A\) is at least \(l+1\). If \(b=l\), only \(W_{l+1}\) remains in the equation. If \(b=l+1\), then \(J_A=\{l+1\}\) and the equation is \(W_l+S+V_{2^l A}=0\), leaving only \(V_{2^l A}\). In either case a single term vanishes. Dividing its index by itself and applying \eqref{eq:6} gives \(m\le T_0\), a contradiction. Thus \(S=0\) in all cases. Together with Section~5.2, this proves Lemma~\ref{lem:pair}.\done

\section{A common initial interval for both counts}\label{common}
Start with the polynomial satisfying \(R(P)>R_0\) assumed in Section~\ref{dual}. Whenever an internal divisor allows a block factorization as in Lemma~\ref{lem:norm}, choose a factor that retains the largest quotient \(R\) and normalize it. The length decreases strictly, so we eventually obtain a factor admitting no further block factorization. In what follows, \(\mathcal D\) is the set of internal steps of this factor and \(d_0\) is its least element. The parameter \(P_0\) may vary with each application of Lemma~\ref{lem:pair}.
\begin{proposition}[A common scale]\label{prop:scale}
Every \(P_0\) obtained by applying Lemma~\ref{lem:pair} satisfies
\begin{equation}\label{eq:17}
 P_0\le 2T_0^{h+1} E^4 d_0.
\end{equation}
Consequently, every step in either family is at most
\begin{equation}\label{eq:18}
 d_0\sqrt R\,T_0^{2100}.
\end{equation}
\end{proposition}

\prf Set \(w_k=P_0m/k,\ w_*=\min w_k\), and write \(D_*=\operatorname{lcm}(\mathcal K)\). We must have \(D_*>R^{10}\), since otherwise \(|\mathcal K|\le\tau(D_*)\le T_0\), contrary to \eqref{eq:10}. Any step \(t<w_*/R\) must divide every \(w_k\), since \(w_k/t>R\). Hence
\begin{equation*}
 t\le\gcd_k w_k=P_0m/D_*<w_*/R^2.
\end{equation*}
The last inequality uses \(\max k\le E\sqrt R\). Thus for two steps on opposite sides of the cutoff \(w_*/R\), the ratio of the larger to the smaller is strictly greater than \(R\), so the steps must be comparable. Every step below \(w_*/R\) therefore divides every step at or above \(w_*/R\). If the lower set were nonempty, its least common multiple would be an internal divisor allowing a block factorization, a contradiction. Hence \(d_0\ge w_*/R\).

For any \(k\in\mathcal K\), we have
\begin{equation}\label{eq:19}
 \frac{w_k}{(w_k,d_0)}\le RE^2.
\end{equation}
For an incomparable pair this follows from the definition of \(R\). For a comparable pair use \(d_0\ge w_*/R\) and \(w_k/w_*\le E^2\). Write \(d_0/P_0=s/t\) in lowest terms. Since \(d_0/P_0=(d_0/w_k)m/k\), we have \(t\le kRE^2\le R^3\). Group the indices \(k\) according to \((t,k)\). There are at most \(\tau(t)\le T_0\) groups. One group contains at least \(\sqrt R/(ET_0)\) distinct positive integers, all at most \(E\sqrt R\). Their common value of \((t,k)\) is therefore at most \(E^2T_0\). Choose any \(k\) in this group. Since \((k,m)=(s,t)=1\), comparison of valuations prime by prime gives \((mt,ks)=(m,s)(t,k)\). Thus
\begin{equation*}
 RE^2\ge\frac{w_k}{(w_k,d_0)}
                =\frac{mt}{(m,s)(t,k)}
                \ge\frac{m}{E^2 T_0}\,\frac{P_0}{d_0}.
\end{equation*}
Substituting \(m\ge R/(2T_0^h)\) gives \eqref{eq:17}.
By \eqref{eq:10}, the steps in both families are at most \(P_0 E\sqrt R\), hence at most
\(2T_0^{h+1}E^5 d_0\sqrt R\).
Since \(h\le60,\ E\le T_0^{390}\), the exponent \(h+1+5\cdot390\) is at most \(2011\), proving \eqref{eq:18}.\done

\section{A local mean-square bound for the exponents}\label{energy}
We return to the complex numbers. The following estimate is independent of \(R\) and applies whether or not the polynomial admits a block factorization.
\begin{lemma}[An estimate on an initial interval]\label{lem:energy}
Suppose \(\mathcal D\ne\varnothing\) and let \(d_0=\min\mathcal D\). For every real \(K\ge1\),
\begin{equation}\label{eq:20}
 \#\{q\in\mathcal D:q\le Kd_0\}
       \le \sum_{n\le Kd_0} b_n^2\le 50^2 K(1+\log K)^2.
\end{equation}
\end{lemma}

\prf Let \(A_*(t)\) denote the count on the left at \(K=t\), and put \(A_*(t)=0\) for \(0\le t<1\). Set
\begin{equation*}
 Z=\sup_{t\ge1} A_*(t)t^{-3/2},\quad
  \rho=\exp(-1/(4Kd_0)),\quad M=\log(100 Z K^{3/2}).
\end{equation*}
We have \(1\le Z<\infty\). By \eqref{eq:1}, \(H_0=(1-x)\sum_{n\ge0}A(n)x^n\). A nonzero coefficient of positive degree has absolute value \(2\) and can occur only at a multiple of a step. Hence on \(|x|=\rho\) we have
\begin{equation*}
 |H_0(x)|\le1+2\sum_{j\ge1}\sum_{q\in\mathcal D}e^{-jq/(4Kd_0)}
       \le1+96Z K^{3/2}\le e^M.
\end{equation*}
Here we used \(\sum_{q\in\mathcal D}e^{-u q/d_0}
=u\int_0^\infty A_*(t)e^{-ut}dt\le 2Z u^{-3/2}\) and
\(\sum_{j\ge1}j^{-3/2}\le3\).

Write \(W(\theta)=\log|H_0(\rho e^{i\theta})|\). Since \(H_0\) has no zeros in the open unit disk and \(H_0=1+O(x^{d_0})\), its analytic logarithm with zero constant term vanishes to order at least \(d_0\) at the origin. Thus all Fourier coefficients of \(W\) with \(|n|<d_0\) vanish. It follows that
\begin{equation*}
 d\nu=(1-W/M)\,d\theta/(2\pi)
\end{equation*}
is a probability measure. For any interval \(I\) of \(d_0\) consecutive positive integers, the functions \(e^{in\theta}\), \(n\in I\), are orthonormal in \(L^2(\nu)\). Applying Bessel's inequality to the constant function \(1\) gives
\begin{equation*}
 \sum_{n\in I}|\widehat W(n)|^2\le M^2.
\end{equation*}
Here \(\widehat W(n)=\int_0^{2\pi} W(\theta)e^{-in\theta}\,d\theta/(2\pi)\). We have
\(\log R_q(x)=-2\sum_{j\ge1,\ j\ {\rm odd}} x^{qj}/j\). Taking real parts halves the coefficients at positive frequencies. Applying M\"obius inversion then gives
\begin{equation*}
 A_n=-\rho^{-n}\widehat W(n)
      =\sum_{j\mid n,\ j\ {\rm odd}}\frac{b_{n/j}}j,\qquad
 b_n=\sum_{j\mid n,\ j\ {\rm odd}}\frac{\mu(j)}j A_{n/j}.
\end{equation*}
Comparison of the coefficients of low degree gives \(b_n=0\) for \(n<d_0\). For each \(j\le K\), the integers in \([d_0,Kd_0/j]\) can be covered by \(\lfloor K/j\rfloor\) intervals of \(d_0\) consecutive integers. Since \(\rho^{-n}\le e^{1/4}\) for \(n\le Kd_0\), the triangle inequality for the Euclidean norm and the bound \(\sum_{j\ {\rm odd}} j^{-3/2}\le2\) give
\begin{equation*}
 \left(\sum_{n\le Kd_0} b_n^2\right)^{1/2}
    \le e^{1/4} M\sqrt K\sum_{j\ {\rm odd}} j^{-3/2}
    \le 2e^{1/4} M\sqrt K.
\end{equation*}
Thus \(A_*(K)\le\sum b_n^2\le 7K M^2\). Suppose \(Z\ge1000\). Divide this inequality by \(K^{3/2}\) and take the supremum over \(K\ge1\). Since \(\log(100Z)>6\), the right-hand side decreases with \(K\), giving \(Z\le 7\log^2(100Z)\). But \(z/\log^2(100z)\) is increasing for \(z\ge1000\) and exceeds \(7\) at \(z=1000\), a contradiction. Substituting \(Z<1000\) gives \(M\le\log(10^5)+(3/2)\log K\), which proves \eqref{eq:20}.\done

\section{The reverse count and the absolute bound}\label{count}
\step{Proof of Theorem~\ref{th:ratio}.}
Fix the factor from Section~\ref{common}. Apply Lemma~\ref{lem:pair} with \(h=0\), so \(E=T_0^{30}\). Each \(n\in\mathcal N,\ k\in\mathcal K\) gives two steps with ratio
\begin{equation*}
 \frac{P_0 n/c}{P_0m/k}=\frac{nk}{cm}.
\end{equation*}
Put \(\delta=(nk,c)\). Since \((nk,m)=1\), the numerator and denominator in lowest terms are \(nk/\delta\) and \(cm/\delta\), respectively. Both exceed \(1\) by \eqref{eq:10}, so the steps are incomparable. Taking \(P_0m/k\) as the first endpoint gives the directed quotient \(nk/\delta\). Since \(\delta\mid2\), its odd part is
\begin{equation*}
 v=\operatorname{odd}(nk)\ge R/T_0^{60}.
\end{equation*}
There are at least \(R/T_0^{60}\) ordered pairs of indices. For fixed \(v\), the product \(nk=2^j v\le R^2\) takes at most \(T_0\) values, each with at most \(\tau(nk)\le T_0\) ordered factorizations. Thus at least \(R/T_0^{62}\) distinct values of \(v\) occur.

For each \(v\), choose \(\alpha\) by the rule for \(h=60\). Each \(\alpha\le R\) is divisible by at most \(T_0\) of these \(v\), so we obtain at least \(R/T_0^{63}\) distinct values of \(\alpha\). Apply Lemma~\ref{lem:pair} again to each such \(\alpha\), now with \(E=T_0^{390}\). This time take \(P_0 n/c\) as the first endpoint and \(P_0m/k\) as the second. The directed quotient is \(cm/\delta\), whose odd part is precisely \(\alpha\). Each \(\alpha\) yields at least \(R/T_0^{780}\) distinct ordered pairs of steps. For fixed \(\alpha\), each endpoint depends injectively on its index. The odd part of the directed quotient distinguishes the families for different \(\alpha\).

The table summarizes the bounds. In the second count \(P_0\) may depend on \(\alpha\).
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Objects counted & Lower bound & Reason\\
\midrule
Index pairs in the first count & \(R/T_0^{60}\) & At least \(\sqrt R/T_0^{30}\) indices per set\\
Distinct odd parts \(v\) & \(R/T_0^{62}\) & At most \(T_0^2\) pairs per odd part\\
Distinct maximal odd parts \(\alpha\) & \(R/T_0^{63}\) & At most \(T_0\) divisors per \(\alpha\)\\
Pairs per \(\alpha\) in the second count & \(R/T_0^{780}\) & At least \(\sqrt R/T_0^{390}\) indices per set\\
\bottomrule
\end{tabular}
\end{center}

By \eqref{eq:18}, both endpoints of every pair lie in the initial interval ending at \(d_0\sqrt R\,T_0^{2100}\). The number of ordered pairs in this interval is at least
\begin{equation*}
 R^2/T_0^{843}.
\end{equation*}
On the other hand, take \(K=\sqrt R\,T_0^{2100}<R\). By \eqref{eq:5}, \(50^2(1+\log K)^2\le T_0\). Thus \eqref{eq:20} bounds the number of steps in the interval by \(\sqrt R\,T_0^{2101}\), so there are at most \(R T_0^{4202}\) ordered pairs. Hence
\begin{equation*}
 R\le T_0^{5045}=R^{5045/10^6}<R.
\end{equation*}
This contradiction proves Theorem~\ref{th:ratio}.\done

\clearpage\section{Localizing the exponents and bounding section ratios}\label{scales}
We now turn to Theorem~\ref{th:length}. The only inputs are the normal form and the block factorization lemma of Section~\ref{normal}, together with the given quotient bound \(B\). We redefine several local parameters, including \(L,F,K,H\), and retain the earlier meanings of \(H_0,b_d,R_d(x),\mathcal D\). From now on, \(c_n\) denotes the coefficient of \(x^n\) in the formal logarithm of \(H_0\).

Among the divisors of \(N_0\), let \(N\) be the least length admitting a counterexample with quotient bound \(B\), and fix such a polynomial \(P\). To invoke minimality after shortening \(P\), we must verify that the shorter counterexample satisfies the same quotient bound.

\subsection{A divisibility chain from the smallest steps}
By Section~2.1, \(P\) admits no nontrivial block factorization. Hence \(\gcd\mathcal D=1,\ \operatorname{lcm}\mathcal D=N\). Every prime \(p\mid N\) divides some directed quotient. Indeed, there are steps divisible by \(p\) and steps coprime to \(p\). If every pair drawn from different classes were comparable, the least common multiple of the steps coprime to \(p\) would give a block factorization. Thus \(p\le B\). Put
\begin{equation}\label{eq:21}
 \begin{gathered}
 F=\lcm(1,\ldots,B),\quad L=16B,\quad \ell=\lceil\log_2 L\rceil,\quad
 K=2000L\ell,\quad H=2^{10K},\\
 T=\lfloor\log_2 N\rfloor,\qquad
 g_t=\lcm\{q\in\mathcal D:q<2^{t+1}\}\quad(0\le t\le T).
 \end{gathered}
\end{equation}
We take the least common multiple of the empty set to be \(1\). We claim that \(F\le2^{4B}=2^{L/4}\). In fact, writing \(f(n)=\lcm(1,\ldots,n)\), we have
\begin{equation*}
 f(2n)\mid f(n)\binom{2n}{n}.
\end{equation*}
For each prime power \(n<p^j\le2n\) we have \(p^{j-1}\le n\), and the binomial coefficient has \(p\)-adic valuation at least \(1\), since the \(j\)th summand in Legendre's formula for this valuation equals \(1\). Iterate the divisibility relation along the powers of two up to the first one at least \(B\). The claimed bound follows from \(\binom{2n}{n}\le2^{2n}\), since the powers of two used in the exponents sum to less than \(4B\).

Clearly \(g_t\mid g_{t+1}\). We also have
\begin{equation}\label{eq:22}
 2^{t-L}\le g_t\le 2^{t+L}.
\end{equation}
To see this, observe that any two steps \(q\le e\) satisfy \(q\mid Fe\). If they are comparable, then \(q\mid e\), and otherwise \(q/(q,e)\le B\).
Thus the least step \(q_0\) divides every \(Fe\), whence \(q_0\mid F\). Similarly, the greatest step \(Q\) satisfies \(N\mid FQ\). The ratio of consecutive steps in increasing order is at most \(B\). Otherwise every step to the left of the gap would divide every step to the right, and the least common multiple of the steps on the left would give a block factorization. After adjoining \(1,N\) to the ordered list, every consecutive ratio is at most \(F\). The last entry \(q_*\) below \(2^{t+1}\) therefore satisfies \(q_*\ge 2^t/F\). Now \(q_*\mid g_t\mid Fq_*\) gives \eqref{eq:22}, with \(g_t=N\) if \(q_*=N\). The same argument shows that for any \(X\ge1\), the least common multiple of the steps at most \(X\) is at most \(FX\).

Some step \(e\) is incomparable with \(q_0\), since otherwise \(q_0\) would give a block factorization. It satisfies \(e\le Bq_0\le BF\). The shorter polynomial constructed below will retain the first \(BF+1\) coefficients and hence this incomparable pair.

\subsection{From the parity of sign changes to the integer exponents}
Knowledge of \(b_d\bmod 2\) leaves open the possibility of large even exponents. By working to successively higher \(2\)-adic precision, we shall transfer the block structure of \(\mathcal D\) to all nonzero \(b_d\).

Write \(j(d)=\lfloor\log_2 d\rfloor,\ U_j=\max_{j(d)=j}|b_d|\), extending the exponent sequence by zero outside its support. Put
\begin{equation*}
 A=20L,\quad \mathcal V_j=\lceil\log_2(2+U_j)\rceil,\quad
            \mathcal R_j=A \mathcal V_j .
\end{equation*}
\begin{lemma}[Localization of exponents]\label{lem:loc}
For every scale \(t\) we have
\begin{equation}\label{eq:23}
 b_d\ne0,\quad j(d)-t\ge \mathcal R_{j(d)}
                           \quad\Longrightarrow\quad g_t\mid d .
\end{equation}
\end{lemma}

\prf For each subset \(Y\) of the steps, define
\begin{equation*}
 H_Y=(1-x)\sum_{n\ge0}(-1)^{\sum_{q\in Y}\lfloor n/q\rfloor}x^n,
 \qquad B_Y=\sum_{U\subseteq Y}(-1)^{|Y|-|U|}\log H_U .
\end{equation*}
By inclusion--exclusion, \(\log H_0=\log H_{\mathcal D}=\sum_{Y\subseteq\mathcal D} B_Y\), where the logarithms are formal power series. Each coefficient of \(B_Y\) is divisible by \(2^{\lceil |Y|/2\rceil}\). We interpret congruences throughout this argument in the ring of rational numbers with odd denominator. To prove the divisibility, write each sign as \(1\) minus \(2\) times an indicator. Then \(H_U-1\) is a sum over \(\varnothing\ne W\subseteq U\), each summand being \((-2)^{|W|}\) times an integral power series depending only on \(W\). In the \(r\)th term of the logarithm, the alternating sum retains only the products with \(\bigcup_{i=1}^r W_i=Y\). Their valuations are at least \(\max(|Y|,r)-v_2(r)\ge |Y|/2\), since \(v_2(r)\le r/2\). As \(H_U-1\) has zero constant term, only finitely many terms contribute to any given coefficient.

Suppose \(Y\) splits into a lower part and a nonempty upper part, with every lower step dividing every upper step and every upper step a multiple of \(g_t\). Then \(B_Y\) contains only powers of \(x\) whose exponents are multiples of \(g_t\). Indeed, let \(g\) be the greatest common divisor of the upper steps and divide the sign sequence into blocks of length \(g\). For each \(U\subseteq Y\), the lower steps in \(U\) reproduce their first block up to an overall sign in every block, and the upper steps contribute a constant sign within each block. Thus the quotient of \(H_U\) by the series obtained from its lower steps alone is a series in \(x^g\). Taking logarithms and summing with alternating signs cancels all terms coming from the lower steps alone. This also covers the case of an empty lower part.

Fix an integer \(s\ge2\), and let \(\mathcal D_s\) consist of the steps \(q\le X=2^{t+1}B^{2s+1}\). Suppose \(|Y|\le 2s,\ \max Y>X\). Starting with the auxiliary value \(2^{t+1}B\), list in increasing order the elements of \(Y\) exceeding that value. There are at most \(2s\) consecutive ratios, one of which must exceed \(B\). Splitting \(Y\) at this gap ensures that every lower step divides every upper step. Moreover, every step generating \(g_t\) divides every upper step. Such a \(B_Y\) therefore contributes only in degrees divisible by \(g_t\), while the valuation bound handles the larger sets. For \(g_t\nmid n\) we obtain
\begin{equation*}
 c_n=[x^n]\log H_0\equiv [x^n]\log H_{\mathcal D_s}
                                               \pmod {2^s} .
\end{equation*}

\step{Periodicity of the truncated logarithm.}
Put \(L_s=2\operatorname{lcm}(\mathcal D_s)\le 2FX\). The sign sequence associated with the truncated set of steps has period \(L_s\). Hence \(H_{\mathcal D_s}=1+2V(x)/(1-x^{L_s})\), where \(V\) is an integral polynomial of degree at most \(L_s\) with \(V(0)=0\). The \(r\)th term of the logarithm contains a factor \(2^r/r\). Since \(r-v_2(r)\ge s\) for \(r>2s\), only the first \(2s\) terms need be retained modulo \(2^s\). Set \(a=s+\lceil\log_2(2s)\rceil,\ T_s=2^a L_s\). For each retained term we have \(v_2\binom{2^a}{l}\ge a-v_2(l)\ge s\) for \(1\le l<r\). Expanding with \(x^{L_s}=1-(1-x^{L_s})\) shows that modulo \(2^s\), the polynomial \(1-x^{T_s}\) is divisible by \((1-x^{L_s})^r\), with quotient of degree at most \(T_s-rL_s\). Thus \((1-x^{T_s})\log H_{\mathcal D_s}\) has degree at most \(T_s\) after reduction. We conclude that
\begin{equation}\label{eq:24}
 \begin{gathered}
  n,n'>0,\quad g_t\nmid n,\ g_t\nmid n',\quad n\equiv n'\pmod {T_s}\\
        \Longrightarrow\quad c_n\equiv c_{n'}\pmod {2^s},
       \qquad T_s\le 2^{t+3Ls}.
  \end{gathered}
\end{equation}
The bound on the period follows from
\begin{equation*}
 \log_2 T_s\le t+2+\log_2 F+(2s+1)\log_2 B+2s
              \le t+3Ls .
\end{equation*}
More precisely, comparing coefficients in degrees \(n>T_s\) for the truncated logarithm allows us to decrease the index by \(T_s\) repeatedly until it lies in \(1,\ldots,T_s\). In particular, a positive multiple of \(T_s\) reduces to \(T_s\) itself. We never replace the coefficient at \(n=T_s\) by the constant term. We pass between the original and truncated logarithms only at the two endpoints, both of which satisfy the nondivisibility condition.

\step{Excluding distant nonmultiples by inversion.}
The logarithmic expansion and M\"obius inversion give
\begin{equation}\label{eq:25}
 c_n=-2\sum_{k\mid n,\ k\ {\rm odd}}\frac{b_{n/k}}k,\qquad
 b_n=-\frac12\sum_{k\mid n,\ k\ {\rm odd}}\frac{\mu(k)}k c_{n/k}.
\end{equation}
If \((k,F)=1\), then \(c_{nk}=c_n/k\), since \(b_d\) is supported on the divisors of \(N\) and every prime divisor of \(N\) divides \(F\). Indeed, \(k\) is odd and \((k,N)=1\). Reindexing the first sum by the subscript \(d\) of \(b_d\) shows that we need not assume \((k,n)=1\).

Suppose \(g_t\nmid d,\ b_d\ne0,\ d>T_s\). First assume that some odd prime \(p\) satisfies \(v_p(d)>v_p(T_s)\). For each odd squarefree \(l\mid d,\ p\nmid l\), put \(n=d/l\). By the Chinese remainder theorem we may choose a positive integer \(k\) coprime to \(F\) such that
\begin{equation*}
 k\equiv p^{-1}\pmod{[T_s/p^{v_p(T_s)},\,2^s]}.
\end{equation*}
The prescribed residue is a unit, and at the remaining primes dividing \(F\) we may prescribe the residue \(1\). Then \(nk\equiv n/p\bmod T_s\), since \(p^{v_p(T_s)}\mid n/p\) and the congruence for \(k\) handles the other prime powers. Neither index is divisible by \(g_t\), as \(g_t\nmid d\), \(g_t\mid N\) and \((k,F)=1\). Thus \eqref{eq:24} gives \(c_n/k\equiv c_{n/p}\bmod 2^s\), or equivalently \(c_n\equiv c_{n/p}/p\bmod 2^s\). Pairing the terms indexed by \(l,pl\) in the second sum in \eqref{eq:25} gives
\begin{equation*}
 \frac{\mu(l)}l\left(c_{d/l}-\frac1p c_{d/(pl)}\right)
       \equiv0\pmod{2^s}.
\end{equation*}
Consequently \(2^{s-1}\mid b_d\).

If there is no such odd prime, then \(d>T_s\) forces \(v_2(d)>v_2(T_s)\). For any odd \(l\mid d\) put \(n=d/l\). Choose \(k\) coprime to \(F\), congruent to \(1\) modulo the odd part of \(T_s\) and to \(3\) modulo \(4\). Then \(nk\equiv n\bmod T_s\), so \(c_n/k\equiv c_n\bmod 2^s\). Since \(v_2(1/k-1)=1\), we have \(2^{s-1}\mid c_n\) and hence \(2^{s-2}\mid b_d\).

Taking \(s=\lfloor\log_2|b_d|\rfloor+3\) rules out both divisibilities. Thus \(g_t\nmid d,\ b_d\ne0\) implies \(d\le T_s\). Since \(s\le4\mathcal V_{j(d)}\), \eqref{eq:24} yields
\(j(d)-t\le 3Ls\le12L\mathcal V_{j(d)}<\mathcal R_{j(d)}\), as required in \eqref{eq:23}.\done

\subsection{The number of scales affected by large exponents}
Set
\begin{equation*}
 \varepsilon=1/100,\quad C=4L,\quad D=10^4L,\quad
  E_t=\max_{0\le j\le T}(\mathcal R_j-\varepsilon|j-t|).
\end{equation*}
We call \(t\) a \emph{good scale} if \(E_t\le K\). At a good scale \(t\) we therefore have \(\mathcal R_j\le K+\varepsilon|j-t|\) for every \(j\).

\begin{lemma}[Proportion of good scales]\label{lem:many}
At least \((T+1)/2\) of the scales \(0,\ldots,T\) are good.
\end{lemma}
\prf By \eqref{eq:22} and \eqref{eq:23},
\begin{equation}\label{eq:26}
 \sum_{j(d)=j}|b_d|\le 2^{L+2+2\mathcal R_j}.
\end{equation}
Indeed, if \(j\ge \mathcal R_j\), every index of a nonzero exponent at dyadic level \(j\) is a multiple of \(g_{j-\mathcal R_j}\), giving at most \(2^{L+1+\mathcal R_j}\) such indices. For \(j<\mathcal R_j\) the same bound follows by counting all indices at that level. Each exponent has absolute value at most \(2^{\mathcal R_j}\).

Consider any set \(\mathcal S\) of indices satisfying \(E_j=\mathcal R_j>K\), with \(|i-j|\ge D\max(\mathcal R_i,\mathcal R_j)\) for every pair of distinct indices. We first prove that
\begin{equation}\label{eq:27}
 \sum_{j\in\mathcal S} U_j\le 12L(T+1).
\end{equation}
For each \(j\in\mathcal S\) choose \(d_j\) with \(|b_{d_j}|=U_j,\ j(d_j)=j\). By the second identity in \eqref{eq:25}, some \(l_j\mid (F,d_j)\) satisfies
\begin{equation*}
 n_j=d_j/l_j,\qquad 2^j/F\le n_j<2^{j+1},
                          \qquad |c_{n_j}|\ge2U_j/L .
\end{equation*}
Indeed, \(d_j\mid N\), so each of its odd squarefree divisors divides \(F\). The absolute values of the corresponding weights in \eqref{eq:25} thus sum to at most
\(\tfrac12\sum_{l\mid F}1/l\le(1+\log F)/2\le L/2\).

\step{Frequencies from cross terms.}
Let \(m\) be the absolute value of a signed sum of at least two distinct \(n_k\). Denote the smallest and largest indices occurring in this sum by \(i,j\), respectively, and put \(\Delta=j-i\). The last term has magnitude at least \(2^j/F\), while the sum of the magnitudes of the other terms is less than \(2^{j-D+2}\). The last term exceeds twice this upper bound in magnitude, so \(m\ge2^{j-C}\). Moreover, \eqref{eq:22} gives \(g_{i+C}\ge2^{i+C-L}>Fn_i\). Every other index \(k>i\) in the sum satisfies \(k-i-C\ge \mathcal R_k\), whence \(g_{i+C}\mid d_k\mid Fn_k\). It follows that \(g_{i+C}\nmid Fm\) and in particular \(g_{i+C}\nmid m\).

If \(d\mid m,\ b_d\ne0,\ h=j(d)\), then
\begin{equation*}
 h<i+C+\mathcal R_h,\qquad \mathcal R_h\le \mathcal R_j+\varepsilon|j-h|,
                                     \quad \mathcal R_j\le\Delta/D.
\end{equation*}
The first inequality follows from \eqref{eq:23} and the second from \(E_j=\mathcal R_j\). If \(h\ge j\), these inequalities would imply \(\Delta+(1-\varepsilon)(h-j)<C+\Delta/D\), a contradiction. Thus \((1+\varepsilon)(j-h)>\Delta-C-\Delta/D\), giving \(j-h>\Delta/2\).

Writing \(\nu=j-h\) and using \eqref{eq:25} and \eqref{eq:26}, we obtain
\begin{equation*}
 |c_m|\le \frac2m\sum_{d\mid m}d|b_d|
 \le 2^{L+C+4+2\Delta/D}\!
                   \sum_{\nu>\Delta/2}2^{-0.98\nu}
 \le 2^{-\Delta/3}.
\end{equation*}
The last step uses \(\sum_{\nu>\Delta/2}2^{-0.98\nu}\le 3\cdot 2^{-0.49\Delta}\) and \(\Delta\ge D=10^4 L\).

\step{Averaging over a sparse set of frequencies.}
Take \(\rho=e^{-1/N}\). On \(|x|=\rho\) the coefficient bound gives \(|H_0(x)|\le 2N/(1-e^{-1})<4N\). Multiply the Fourier expansion
\begin{equation*}
 \log|H_0(\rho e^{i\theta})|
        =\sum_{m\ge1}c_m\rho^m\cos(m\theta)
\end{equation*}
by the nonnegative trigonometric polynomial
\begin{equation*}
 \prod_{j\in\mathcal S}
       \big(1+\operatorname{sign}(c_{n_j})\cos(n_j\theta)\big)
\end{equation*}
and average over the circle. No nonempty signed sum vanishes, so the multiplier has mean \(1\). The terms obtained by selecting a single cosine contribute a total of
\begin{equation*}
 \frac12\sum_{j\in\mathcal S}|c_{n_j}|\rho^{n_j}
     \ \ge\ \frac1{eL}\sum_{j\in\mathcal S} U_j ,
\end{equation*}
where we have used \(n_j\le N\). For the cross terms, fix the first and last indices \(i,j\). In the exponential expansion the absolute values of the coefficients at each available intermediate index sum to \(1+1/2+1/2=2\), and those at each endpoint sum to \(1\). Thus the total contribution for these endpoints is at most \(2^{\Delta/D-\Delta/3}\) in absolute value. We take absolute values separately for each signed choice in the expansion, so coincidences among the resulting frequencies cause no difficulty. For fixed \(j\) the sum of these bounds over all \(\Delta\ge D\) is less than \(1\). Hence
\begin{equation*}
 \sum_{j\in\mathcal S}U_j
       \le eL\big(\log(4N)+T+1\big)\le12L(T+1),
\end{equation*}
which proves \eqref{eq:27}.

\step{Covering the bad scales.}
If \(E_t>K\), choose \(j\) attaining the maximum in the definition of \(E_t\). The triangle inequality gives \(E_j=\mathcal R_j>K,\ |t-j|<100\mathcal R_j\). Order all indices satisfying \(E_j=\mathcal R_j>K\) by nonincreasing \(\mathcal R_j\). In this order, retain an index whenever it satisfies the preceding separation condition with all previously retained indices. Each omitted index \(j\) lies at distance less than \(D \mathcal R_k\) from some retained \(k\) with \(\mathcal R_j\le \mathcal R_k\). Writing \(\mathcal S\) for the retained set, we can therefore bound the number of bad scales by
\begin{equation*}
 3(D+100)\sum_{k\in\mathcal S}\mathcal R_k
   \le 36(D+100)L(T+1)\sup_{v>100\ell}\frac{20Lv}{2^{v-2}}.
\end{equation*}
Here we used \(\mathcal V_k>K/A=100\ell\) and \(U_k\ge2^{\mathcal V_k-2}\). Bounding the supremum by the value at \(v=100\ell\), we find that the proportion of bad scales is at most
\begin{equation*}
 2^{32}L^3\ell\,2^{-100\ell}<1/2 ,
\end{equation*}
since \(L\ge64\) and \(L\le2^\ell\). This proves the lemma.\done

\subsection{Rational factors of low degree at good scales}
Fix a good scale \(t\) and write \(g=g_t\). If \(g\nmid d,\ b_d\ne0,\ j=j(d)\ge t\), then \eqref{eq:23} gives \(j-t<\mathcal R_j\le K+\varepsilon(j-t)\), whence \(j\le t+2K\). Setting \(v=j-t\) and applying \eqref{eq:26} and \eqref{eq:22}, we obtain
\begin{equation}\label{eq:28}
 \sum_{g\nmid d}d|b_d|
      \le 2^{t+L+3+2K}\sum_{v\le2K}2^{v+2\varepsilon|v|}
      \le g\, 2^{6K}.
\end{equation}
The last inequality follows from
\(\sum_{v\le2K}2^{v+0.02|v|}\le2^{2.04K+2}\) and \(2^t\le2^L g\).
We use this estimate to separate the two rational factors in the decomposition
\begin{equation}\label{eq:29}
 \begin{aligned}
   P(x)&=A_g(x)B_g(x^g),\\
   A_g(x)&=\frac1{1-x}\prod_{g\nmid d}R_d(x)^{b_d}
                           =\frac{V(x)}{D_*(x)},\\
   B_g(y)&=(1-(-1)^\epsilon y^{N/g})\prod_{k\mid N/g}R_k(y)^{b_{gk}} .
 \end{aligned}
\end{equation}
All zeros and poles of these factors are roots of unity, their constant terms are \(1\), and \(\deg V,\deg D_*\le g\,2^{7K}\). For \(0\le r<g\) put
\begin{equation*}
 P_r(y)=\sum_{v=0}^{N/g-1}a_{vg+r}y^v,\qquad
   W_r(y)=P_r(y)/B_g(y).
\end{equation*}
We call \(P_r\) the \(r\)th section of \(P\) modulo \(g\), so that \(P(x)=\sum_{r<g}x^rP_r(x^g)\). By \eqref{eq:29}, \(W_r\) is the corresponding section of \(A_g\). Once we have removed the common factor \(B_g\), \eqref{eq:28} will allow us to bound the degrees of these rational functions independently of \(g\).

\subsection{Classification of sections and degree bounds}
For \(g=g_t\), partition the steps according to their divisibility relation with \(g\). We represent the three classes by the sets
\begin{equation*}
 \begin{aligned}
    \mathcal L_g&=\{q\in\mathcal D:q\mid g,\ q<g\},&
    \mathcal U_g&=\{k:gk\in\mathcal D\},\\
    \mathcal C_g&=\{q/g:q\in\mathcal D,\ q\nmid g,\ g\nmid q\}.&&
 \end{aligned}
\end{equation*}
If \(q/g\in\mathcal C_g\), then \(q\ge2^{t+1}\). Every step generating \(g\) is smaller than \(q\) and hence divides \(Fq\). Thus \(g\mid Fq\), so the reduced denominator \(g/(q,g)\) divides \(F\). At least one step \(e\) generating \(g\) fails to divide \(q\). Consequently \(e,q\) are incomparable, and \(q/(q,g)\mid q/(q,e)\). The reduced numerator is therefore at most \(B\).

Let \(D_0\) be the least common multiple of the reduced denominators in \(\mathcal C_g\), with value \(1\) for the empty set. Then \(D_0\mid(g,F)\). Write
\begin{equation*}
 \lambda_g=\left[\sum_{q\in\mathcal L_g}g/q\right]_2,\qquad
 s=\lfloor rD_0/g\rfloor,\qquad
 \eta_{g,r}=(-1)^{\sum_{q\in\mathcal L_g}\lfloor r/q\rfloor}.
\end{equation*}
It follows from \eqref{eq:1} that
\begin{equation}\label{eq:30}
 \begin{aligned}
 P_r(y)&=\eta_{g,r}Q_{g,s}(y),\qquad
 Q_{g,s}(y)=\sum_{v=0}^{N/g-1}(-1)^{e_{g,s}(v)}y^v,\\
 e_{g,s}(v)&=v\lambda_g+
 \sum_{c\in\mathcal C_g}\left\lfloor\frac{D_0v+s}{D_0c}\right\rfloor
 +\sum_{k\in\mathcal U_g}\left\lfloor\frac vk\right\rfloor .
 \end{aligned}
\end{equation}
Indeed, write \(rD_0/g=s+\theta,\ 0\le\theta<1\). Since \(D_0c\) is a positive integer, dropping \(\theta\) from the numerator leaves the floor unchanged. Each \(0\le s<D_0\) occurs for \(r=sg/D_0\), and \(Q_{g,0}=P_0\) is the zeroth section. There are at most \(2D_0\le2F\) distinct \(P_r\).

\begin{lemma}[Degrees of ratios of sections]\label{lem:deg}
At a good scale, the numerator and denominator of each \(W_r\) have degree less than \(H\). Those of each \(Q_{g,s}/Q_{g,0}\) have degree less than \(2H\).
\end{lemma}
\prf In \(\mathbb Q(y)[x]/(x^g-y)\) we have
\begin{equation*}
 D_*(x)\sum_{r=0}^{g-1} x^r W_r(y)=V(x).
\end{equation*}
Treat equal \(W_r\) as a single unknown and compare coefficients in the basis \(1,x,\ldots,x^{g-1}\). This yields a system of \(g\) equations whose coefficients and right-hand sides are polynomials in \(y\) of degree at most \(2^{7K}+1\). The matrix has full column rank. Before multiplication by \(D_*\), each column is the sum of a nonempty subset of the basis vectors, and these subsets are pairwise disjoint. Multiplication by \(D_*\) is invertible, since \(x^g-y\) is Eisenstein at the prime \(y\) and the image of \(D_*\) is nonzero, as one sees by substituting \(y=x^g\). Selecting a full set of independent rows and applying Cramer's rule, we bound both the numerator and denominator degrees of each \(W_r\) by
\begin{equation*}
 2F(2^{7K}+1)<H=2^{10K}.
\end{equation*}
The second assertion follows from \eqref{eq:30}, since \(Q_{g,s}/Q_{g,0}=\eta_{g,r}W_r/W_0\).\done

\step{Sections and matrix rank.}
By \eqref{eq:30}, the coefficient matrix \((a_{vg+r})_{0\le r<g,\ 0\le v<N/g}\) has at most \(D_0\) distinct rows up to sign. Its rank over the rationals is therefore at most \(D_0\le F\). This count holds for every \(g_t\). At a good scale we also have a degree bound for the ratios of sections, which will let us recover each ratio from a finite initial segment in the next section.

\section{Splicing and the length bound}\label{splice}
\subsection{Finite records determining the rational functions}
Put \(M=4H+1\) and retain only good scales satisfying \(g>BF,\ N/g\ge M\). By \eqref{eq:22}, \(g_t\le BF\) implies \(t\le L+\log_2(BF)\), while \(N/g_t<M\) implies \(t>T-L-\log_2 M\). We discard at most \(4L+10K+6\) scales in total at the two ends.

At each retained scale we record only the pair
\begin{equation}\label{eq:31}
 \left(\lambda_g,\mathcal S_g\right),\qquad
 \mathcal S_g=\{q/g:q\in\mathcal D,\quad 1/F\le q/g\le M\}.
\end{equation}
By the bounds on numerators and denominators in the preceding section, \(\mathcal C_g\) consists precisely of the elements of \(\mathcal S_g\) whose reduced numerator and denominator both exceed \(1\). The record also determines \(D_0\) and \(\mathcal U_g\cap[1,M]\). For \(0\le v<M\), all terms with \(k>M\) in \eqref{eq:30} vanish. Thus the record determines the first \(M\) coefficients of each \(Q_{g,s}\).

Since \(Q_{g,0}(0)=1\), these coefficients in turn determine the first \(M\) Taylor coefficients of \(Q_{g,s}/Q_{g,0}\) at the origin. By Lemma~\ref{lem:deg}, the difference of the cross products of any two candidate fractions has degree less than \(4H\). If their first \(M\) coefficients agree, this difference vanishes identically. Thus \eqref{eq:31} determines each ratio of sections exactly.

\subsection{A shorter counterexample from two identical records}
\begin{proposition}[Splicing]\label{prop:splice}
Distinct values of \(g\) at the retained scales have distinct records.
\end{proposition}

\prf Suppose \(g_1<g_2\) have the same record. By \eqref{eq:21}, \(g_1\mid g_2\mid N\). The two values of \(D_0\) agree, and in the field of rational functions we have
\begin{equation*}
 Q_{g_2,s}=J Q_{g_1,s}\quad(0\le s<D_0),\qquad
 J(y)=\frac{Q_{g_2,0}(y)}{Q_{g_1,0}(y)} .
\end{equation*}
Write \(J=U/V\) in lowest terms. Then \(U\) divides every \(Q_{g_2,s}\) and \(V\) divides every \(Q_{g_1,s}\). By \eqref{eq:30}, both \(U(x^{g_2})\) and \(V(x^{g_1})\) divide \(P(x)\). Hence all zeros and poles of \(J\) lie on the unit circle.

Put
\begin{equation*}
 \widetilde P(x)=P(x)J(x^{g_1}),\qquad N'=g_1N/g_2 .
\end{equation*}
More explicitly, grouping terms by residue class modulo \(g_1\) gives
\begin{equation*}
 \widetilde P(x)=\sum_{r=0}^{g_1-1}x^r\eta_{g_1,r}
               Q_{g_2,\lfloor rD_0/g_1\rfloor}(x^{g_1}).
\end{equation*}
Each section on the right has exactly \(N/g_2\) coefficients, all equal to \(1\) or \(-1\). Thus \(\widetilde P\) is a Littlewood polynomial of length \(N'\), and the root condition just established shows that it is cyclotomic. Since \(J(0)=1\), the first \(g_1\) coefficients are unchanged. As \(g_1>BF\), the incomparable pair identified in Section~10.1 survives, so \(\widetilde P\) is again a counterexample.

It remains to prove that \(R(\widetilde P)\le B\). Since \(\lambda_{g_1}=\lambda_{g_2}\) and \(\mathcal C_{g_1}=\mathcal C_{g_2}\), formula \eqref{eq:30} gives a representation of the form \eqref{eq:1} with step set
\begin{equation}\label{eq:32}
 \mathcal L_{g_1}\ \sqcup\ g_1\mathcal C_{g_1}\
                               \sqcup\ g_1\mathcal U_{g_2}.
\end{equation}
The first class consists of divisors of \(g_1\) strictly between \(1\) and \(g_1\). Steps in the last class are multiples of \(g_1\), while those in the middle class are incomparable with \(g_1\). In the middle class, \(g_1 c>1\) is an original step, and
\(N'/(g_1c)=N/(g_2c)\)
is an integer greater than \(1\). Similarly, \(g_2k\in\mathcal D\) ensures that each step in the last class is a divisor of \(N'\) strictly between \(1\) and \(N'\). By uniqueness in Lemma~\ref{lem:norm}, \eqref{eq:32} is indeed the step set of \(\widetilde P\).

The first two classes belong to the original step set, and multiplying the last two classes by \(g_2/g_1\) puts them in the original step set as well. Every step in the first class divides every step in the last. Hence the reduced ratio of each new incomparable pair already occurs in the original step set, and the quotient bound is preserved. Since \(N'\) is a proper divisor of \(N\), this contradicts minimality.\done

\subsection{Counting the records}
\step{Proof of Theorem~\ref{th:length}.}
Since \(P\) admits no nontrivial block factorization, the ratio of consecutive steps in increasing order is at most \(B\). Dividing the larger step by the smaller gives a fraction whose reduced numerator and denominator are both at most \(B\), so the ratio is at least \(1+1/B\). As \((1+1/B)^B>2\), we obtain
\begin{equation*}
 |\mathcal S_g|\le 1+B(1+\log_2(MF))\le12BK.
\end{equation*}
The steps represented in \(\mathcal S_g\) form a contiguous segment of the ordered list, so their consecutive ratios are consecutive ratios in the original list. The first entry of \(\mathcal S_g\) has denominator at most \(F\) and numerator at most \(MF\). Encoding the first entry and the successive ratios, with a symbol for early termination, we bound the number \(S\) of records by
\begin{equation*}
 \begin{aligned}
 S &\le 2(1+MF^2)(1+B^2)^{12BK},\\
 \log_2 S &\le 11K+30BK\log_2 B
       \le40BK\log_2 B
       \le 4.48\cdot10^6 B^2(\log_2 B)^2 .
 \end{aligned}
\end{equation*}
This encoding includes the empty set. If the first entry comes from \(\mathcal L_g\), then it is the reciprocal of an integer and \(q/g\ge1/F\) bounds its denominator. In the remaining cases the denominator bound follows from Section~10.5 or from integrality. The estimates use \(\log_2 M\le10K+3,\ \log_2 F\le L/4,\ \log_2(1+B^2)\le2.5\log_2 B\) and
\(\ell\le 3.5\log_2 B\).

By \eqref{eq:22}, each \(g\) occurs at most \(2L+1\) times. Lemma~\ref{lem:many} and Proposition~\ref{prop:splice} now give
\begin{equation*}
 (T+1)/2\le 4L+10K+6+(2L+1)S .
\end{equation*}
Write \(X=B^2\lceil\log_2 B\rceil^2\), so that \(K=32000B\ell\le112000X\). Since \(T+1\le128KS\), we have
\begin{equation*}
 \log_2(T+1)\le7+\log_2 K+4.48\cdot10^6 X<10^7 X.
\end{equation*}
It follows that \(N<2^{T+1}<\mathcal G(B)\).\done

\section{Minimal counterexample lengths and a finite test}\label{final}
\step{Proof of Corollary~\ref{cor:main}.}
Let \(\mathcal B\) be the set of counterexample lengths minimal under divisibility. Every counterexample length has a divisor in \(\mathcal B\), since it has only finitely many divisors. For \(b\in\mathcal B\), choose a counterexample of length \(b\). By Theorem~\ref{th:ratio} we may take \(B=R_0\) in Theorem~\ref{th:length}. We obtain a divisor of \(b\) that is itself a counterexample length and is less than \(\mathcal G(R_0)\). By minimality this divisor must equal \(b\). Thus \(\mathcal B\) is finite.

Conversely, given any normalized counterexample \(P\) of length \(b\) and any positive integer \(m\), consider
\begin{equation*}
 P(x)\big(1+x^b+x^{2b}+\cdots+x^{(m-1)b}\big).
\end{equation*}
This polynomial has length \(mb\). Its coefficients form \(m\) identical blocks of signs, and all its roots lie on the unit circle. The first \(b\) coefficients are unchanged. Reading off successive sign changes shows that all steps below \(b\) are unchanged as well. In particular an incomparable pair survives, so every multiple \(mb\) is a counterexample length.\done

\begin{corollary}[Periodicity of the set of lengths]\label{cor:period}
The set of counterexample lengths is periodic on the positive integers. Let \(D_{\mathcal B}=\lcm\{b:b\in\mathcal B\}\), with the convention \(D_\varnothing=1\). Then \(D_{\mathcal B}\) is a period, and the natural density of this set is
\begin{equation*}
 \sum_{\varnothing\ne S\subseteq\mathcal B}
                \frac{(-1)^{|S|+1}}{\lcm(S)} .
\end{equation*}
\end{corollary}
\prf By Corollary~\ref{cor:main}, membership is determined by the disjunction of the finitely many conditions \(b\mid N\) for \(b\in\mathcal B\). Each condition has period \(D_{\mathcal B}\). In one full period there are exactly \(D_{\mathcal B}/\lcm(S)\) common multiples of all \(b\in S\) for any nonempty \(S\subseteq\mathcal B\). Inclusion--exclusion followed by division by the period gives the density. In particular, if \(b\) is any counterexample length, this density is at least \(1/b\).\done

\subsection{A decision procedure using integer arithmetic}
Put \(X_0=\mathcal G(R_0)\). Since \(R_0\) is a power of two, \(\lceil\log_2 R_0\rceil=2^{10^{12}}\), and the entire bound can be expressed using integer powers. Use \(X_0\) as a strict upper bound in the following procedure.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every \(2\le N<X_0\), enumerate all subsets \(\mathcal D\) of \(\{q:q\mid N,\ 1<q<N\}\) that fail to form a divisibility chain.
\item Construct \(P_{\mathcal D}\) by \eqref{eq:1} and test in \(\mathbb Z[x]\) whether
\begin{equation*}
 (1-x^{2N})^N\equiv0\pmod{P_{\mathcal D}(x)} .
\end{equation*}
If the congruence holds, return \(N,\mathcal D,P_{\mathcal D}\) and stop.
\item If the search finishes without a match, the conjecture holds.
\end{enumerate}
Necessity follows from the restriction on the orders of the roots in Section~\ref{normal} and the equality \(\deg P_{\mathcal D}=N-1\). Conversely, if the congruence holds, every root of \(P_{\mathcal D}\) is a root of unity. Uniqueness of its step set and the chain criterion then show that \(P_{\mathcal D}\) is a counterexample. Since the leading coefficient of the modulus is \(\pm1\), repeated squaring modulo this polynomial uses exact integer arithmetic. Corollary~\ref{cor:main} guarantees that the search range suffices.

\step{Example.}
At length \(6\) the only subset that fails to be a chain is \(\{2,3\}\). It gives the polynomial
\(1+x-x^2+x^3-x^4-x^5\).
Direct factorization yields
\begin{equation*}
 P_{\{2,3\}}(x)=(1-x)(1+2x+x^2+2x^3+x^4).
\end{equation*}
Dividing the quartic factor by \(x^2\) and setting \(z=x+x^{-1}\) gives \(z^2+2z-1\). One of its roots is \(-1-\sqrt2<-2\), so the quartic has a root outside the unit circle. Step~(2) therefore rejects this candidate.

\step{Conclusion.}
The conjecture reduces to a finite problem with an explicit cutoff. The cutoff is far beyond the reach of exhaustive enumeration. It remains to determine whether the finite set \(\mathcal B\) is empty.

\par\medskip
\noindent{\bfseries\color{navy}AI disclosure.}\enspace Yiran Lv directed the research. OpenAI Codex contributed substantially to the mathematical derivations, the writing and the verification code. Human review has covered parts of the manuscript and remains incomplete. The proofs await independent verification. The computations cover only small lengths.

\end{document}